\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,graphicx,tikz,booktabs,array}
\usepackage[a4paper,hmargin=27mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,microtype,xcolor}
\definecolor{ink}{HTML}{18324C}
\definecolor{tealblue}{HTML}{006355}
\definecolor{copper}{HTML}{99431C}
\colorlet{quiet}{ink!80}
\colorlet{deepteal}{tealblue}
\colorlet{brick}{copper}
\usepackage[breaklinks=true,bookmarksnumbered=true,bookmarksdepth=2,
  colorlinks=true,linkcolor=ink,urlcolor=tealblue,citecolor=tealblue,
  pdfauthor={Junru Li},pdfdisplaydoctitle=true,
  pdftitle={Simple Prime Factors of Repunits},
  pdfsubject={Diophantine approximation, powerful numbers and repunits}]{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\usepackage[figure]{hypcap}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt,leftmargin=*}
\allowdisplaybreaks[2]
\numberwithin{figure}{section}
\numberwithin{table}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\crefname{remark}{Remark}{Remarks}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\numberwithin{equation}{section}
\newcommand{\e}{\mathrm e}
\newcommand{\ph}{\varphi}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\ord}{ord}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\Cp}{\mathbb C_p}
\newcommand{\OO}{\mathcal O}
\newcommand{\Ainf}{A_{\mathrm{inf}}}
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\mass}{\mathrm d\mu}
\newcommand{\prof}{\mathcal M}
\newcommand{\odd}{\mathrm{odd}}
\newcommand{\paperurl}[2]{\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/#1-December-14-2026/paper.pdf}{\emph{#2}}}
\newcommand{\giturl}[1]{\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/#1-December-14-2026/build/main.tex}{source at \texttt{d8a83e95f278}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ddelta}{\mathcal E}
\newcommand{\cost}{\mathcal F}
\newcommand{\one}{\mathbf 1}

\newcommand{\J}{\mathcal J}
\newcommand{\Dv}{\mathfrak D}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\wt}{\widetilde}
\newcommand{\arch}{\mathcal A}
\newcommand{\VV}{\mathcal V}
\newcommand{\CC}{\mathcal C}
\newcommand{\ud}{\,\mathrm d}

\title{\vspace{-1\baselineskip}\LARGE\bfseries Simple Prime Factors of Repunits}
\author{Junru Li\thanks{This work was primarily generated by GPT-6.3 Astra. The author understands the research questions and the results but does not understand the intermediate steps of the proofs.}}
\date{December 16, 2026}

\begin{document}
\maketitle
\begin{abstract}
For every integer base $a\ge2$ and every length $n\ge7$, we prove that the repunit $N_n(a)=1+a+\cdots+a^{n-1}$ has an odd prime factor of multiplicity one that does not divide $a-1$. At length seven, the product $W_7(a)$ of all such primes exceeds $(a/(4\cdot10^{10}))^{1/8}$. We obtain this bound by applying a spectral height inequality at four embeddings of a real cyclotomic field. A sieve on seventh roots of unity modulo prime squares covers the remaining bases $2\le a<4\cdot10^{10}$. Combining the two estimates gives the uniform lower bound $W_7(a)>a^{4/61}$ for all $a\ge2$. We also give quantitative bounds for signed powers and homogeneous repunits. At length six we prove the existence of a simple prime factor whenever $a$ or $a-1$ is powerful.

\end{abstract}

\section{Introduction}\label{sec:intro}

A prime $p$ is a \emph{simple prime factor} of $m$ if $p\mid m$ and $p^2\nmid m$. We write $p\parallel m$. A positive integer is \emph{powerful} if it has no simple prime factor. For integers $a\ge2$ and $n\ge2$, consider the repunit
\[
                   N_n(a)=\frac{a^n-1}{a-1}=1+a+\cdots+a^{n-1}.
\]
How large must $n$ be to rule out a powerful repunit in every base? The examples $N_3(18)=7^3$, $N_4(7)=20^2$ and $N_5(3)=11^2$ show that any such threshold is at least six. We prove that seven suffices.

For a positive integer $m$ put
\[
 P(m)=\prod_{p\parallel m}p,\qquad \rad(m)=\prod_{p\mid m}p ,
\]
where both products run over primes and an empty product is one.

For example, $N_6(2)=63=3^2\cdot7$ has radical $21$ but $P(63)=7$. In general $m$ is powerful exactly when $P(m)=1$. Taking logarithms turns the product into a sum
\[
                  \log P(m)=\sum_{p\parallel m}\log p .
\]
This form lets us study one prime at a time. Even a small positive lower bound for the sum guarantees a simple prime factor.

\begin{theorem}\label{thm:ordinary}
For all integers $a\ge2$ and $n\ge7$ there is an odd prime $p\parallel N_n(a)$ with $p\nmid a-1$. For $n\ge9$ both signs satisfy
\begin{equation}\label{eq:main}
                         P(a^n\pm1)>a+1 .
\end{equation}
Thus for odd $n\ge9$ the quotient $(a^n+1)/(a+1)$ also has an odd simple prime factor coprime to $a+1$.
\end{theorem}

To see why the bound for signed powers suffices, factor $a^n-1$ as $(a-1)N_n(a)$. The simple primes of $a^n-1$ that divide $a-1$ have product at most $a-1$. By \eqref{eq:main} at least one simple prime $p$ lies outside this set. Dividing by $a-1$ leaves its exponent unchanged. It is odd, since $2\mid a^n-1$ implies $2\mid a-1$. For odd $n$ the same argument works with $a+1$ and $a^n+1$.

The difficulty at the shorter lengths is to account for the primes lost in this division. At length eight we factor the quotient first and use two quartic substitutions. At length seven we estimate the contribution of primes for which $a$ has order seven. At length six, \cref{thm:short} treats all bases for which $a$ or $a-1$ is powerful.

\subsection{Signed Powers and Length Eight}

We first bound the contribution of simple prime factors of $x^n\pm y^n$. Set
\[
 \alpha_8=1.006,\qquad
 \alpha_n=1.25+.192(n-9)\quad(n\ge9).
\]

\begin{theorem}\label{thm:quant}
Let $x>y\ge1$ be coprime integers. For $n\ge8$,
\begin{equation}\label{eq:quant}
 P(x^n\pm y^n)>\e^{-4.8}x^{\alpha_n}.
\end{equation}
When $y=1$ the factor $\e^{-4.8}$ can be replaced by $\e^{-2.8}$. In particular,
\begin{equation}\label{eq:quot}
 P\left(\frac{x^n-y^n}{x-y}\right)>\e^{-4.8}x^{\alpha_n-1},
 \qquad
 P(N_n(a))>\e^{-2.8}a^{\alpha_n-1}.
\end{equation}
\end{theorem}

Indeed, if $p\parallel uv$, then $p$ divides exactly one factor and occurs there just once. Thus $P(uv)\le P(u)P(v)$ even when $u$ and $v$ have common factors. Taking $u=x-y$ and using $P(u)\le u<x$ explains the loss of one in the exponent in \eqref{eq:quot}.

At length eight this leaves the small exponent $.006$. We can improve it by exploiting the factorization of $x^8-y^8$. Write $P_{\odd}(m)$ for the product restricted to odd simple prime factors.

\begin{theorem}\label{thm:eight}
For coprime integers $a>b>0$,
\begin{equation}\label{eq:eightmain}
 P_{\odd}\left(\frac{a^8-b^8}{a-b}\right)>
                   \max\left\{1,\e^{-1.976}a^{.339}\right\}.
\end{equation}
If $b=1$, the quantitative term can be replaced by $\e^{-1.125}a^{.339}$.
\end{theorem}

Since $\gcd(a-1,N_8(a))\mid8$, every odd prime factor in the case $b=1$ is coprime to $a-1$. The proof for $b=1$ requires no enumeration of pairs. The general case reduces to six small pairs.

\subsection{Length Seven}

For $p\nmid a$ the order $\ord_p(a)$ is the least positive $j$ with $a^j\equiv1\bmod p$. A prime divisor of $a^k-1$ is \emph{primitive} if it divides none of the terms $a^j-1$ with $1\le j<k$, or equivalently if $\ord_p(a)=k$. For $k\ge2$ let $W_k(a)$ be the product of the odd primitive primes that divide $a^k-1$ exactly once.

For $k=7$ the order divides seven, so it is either one or seven. The order is one exactly at the primes dividing $a-1$. At every other prime, division by $a-1$ leaves the multiplicity unchanged. Hence
\[
 W_7(a)=\prod_{\substack{p\parallel N_7(a)\\\ord_p(a)=7}}p,\qquad
 P(a^7-1)\le P(a-1)W_7(a).
\]
For a concrete example, $N_7(8)=7\cdot127\cdot337$. Here $7$ divides $8-1$, while $8$ has order seven modulo both $127$ and $337$. In general, if $a\equiv1\bmod7$, then $N_7(a)\equiv7\bmod49$. In this case $7$ itself is simple and $\ord_7(a)=1$. We seek a simple prime factor distinct from $7$ in every base.

\begin{theorem}\label{thm:seven}
For every integer $a\ge2$ there exists a prime $p$ such that
\[
       \ord_p(a)=7,\qquad p\parallel N_7(a).
\]
Thus $W_7(a)\ge29$. Even when $7\parallel N_7(a)$ there is a second simple prime factor.
\end{theorem}

The proof splits at $X=4\cdot10^{10}$. The height argument gives $W_7(a)>(a/X)^{1/8}$. This proves existence as soon as $a\ge X$. Below $X$ the right side is less than one, so the inequality alone allows the empty product. A sieve rules out that possibility.

\begin{theorem}[Finite Range]\label{thm:finiteall}
For every integer $2\le a<4\cdot10^{10}$ we have $W_7(a)>1$.
\end{theorem}

The sieve in \cref{sec:finite} tests for a counterexample without factoring each $N_7(a)$ completely. First remove $7$ if present. Then, for each prime $p\le X^{6/5}$ whose square divides the remaining integer, remove its full power. If there is no simple prime left, every remaining prime exceeds $X^{6/5}$. Five such factors, counted with multiplicity, would already exceed $X^6>N_7(a)$. With at most four factors, a powerful remainder must be a square or a cube. This leaves two elementary tests. We justify the computation in \cref{sec:checks}.

\begin{theorem}[Product Bound]\label{thm:analytic}
For every integer $a\ge2$ we have $W_7(a)>(a/(4\cdot10^{10}))^{1/8}$. If $a\ge75\,000\,000$ and either $a$ is even or $a(a-1)$ is not squarefree, then $W_7(a)>1$. For $a\ge10^6$ we have
\begin{equation}\label{eq:sevenW}
 W_7(a)>\left(\frac{a}{5\cdot10^{10}}\right)^{.127}
          \left(\frac a{\rad(a)}\right)^{.296}\frac a{P(a-1)} .
\end{equation}
\end{theorem}

\begin{proof}[Proof of \cref{thm:seven} and the case $n=7$ of \cref{thm:ordinary}]
For $a<X$ use \cref{thm:finiteall}. For $a\ge X$, \cref{thm:analytic} gives
\[
                     W_7(a)>(a/X)^{1/8}\ge1.
\]
Thus in either range some prime $p\parallel N_7(a)$ satisfies $\ord_p(a)=7$. Such a prime does not divide $a-1$. Since $7\mid p-1$ and $p$ is odd, $p\equiv1\bmod14$, and the smallest possible prime is $29$.
\end{proof}

\begin{corollary}[Uniform Bound at Length Seven]\label[corollary]{cor:uniform-seven}
For every integer $a\ge2$,
\[
                         W_7(a)>a^{4/61}.
\]
\end{corollary}
\begin{proof}
Write $W=W_7(a)$ and recall that $X=4\cdot10^{10}$. By \cref{thm:seven} we have $W\ge29$, and by \cref{thm:analytic} we have $W^8>a/X$. Raising the second inequality to the fourth power gives a denominator $X^4$. Since $W^{29}\ge29^{29}>X^4$, multiplying by $W^{29}$ gives
\[
             W^{61}=W^{29}(W^8)^4>29^{29}(a/X)^4>a^4.
\]
Taking the positive $61$st root proves the claim.
\end{proof}

\subsection{From Perfect Powers to Powerful Repunits}

The three examples at the start of the paper are all perfect powers. For an integer $m>1$ to be a perfect power, the exponents in its prime factorization must have a common divisor greater than one. For $m$ to be powerful in the terminology of Golomb \cite{Golomb}, each exponent need only be at least two. The distinction already occurs among repunits. For instance,
\[
                  N_3(88916)=7^2\cdot13^3\cdot271^2 .
\]
The exponents $2,3,2$ have greatest common divisor one. Thus even a complete list of perfect powers would miss this example.

The classical Nagell--Ljunggren equation is
\[
             N_n(a)=b^q,\qquad a,b>1,\quad n>2,\quad q\ge2 .
\]
Nagell \cite{Nagell} studied this equation in 1920. Ljunggren \cite[Sats~1]{Ljunggren} showed that the only squares are $N_4(7)$ and $N_5(3)$. For a nonsquare perfect power we may take $q$ to be an odd prime by replacing $b$ by a suitable power. Bugeaud, Mignotte and Roy \cite[Theorem~1]{BMR} proved that some prime $p\mid a$ must then satisfy $p\equiv1\bmod q$, except in the case $N_3(18)=7^3$.

A second approach restricts the length. Bugeaud, Hanrot and Mignotte \cite{BHM} settled, in particular, the cases in which $n$ has a prime divisor below $13$. Combining earlier exclusions with work of Mih\u{a}ilescu on the case $n=q$ \cite{Diagonal}, Bugeaud and Mih\u{a}ilescu \cite[Theorem~1 and Lemma~3]{BM} showed that every prime dividing $n$ in a further solution must be at least $29$. They also showed that $n$ has at most four prime factors counted with multiplicity. Bennett and Levin \cite[Theorem~1]{BL} reduced four to three.

The preprint \cite[Theorem~8.1 and Corollary~8.2]{Beal} completes this argument for positive integers. For $n\ge12$ it gives a prime of multiplicity one or two in $N_n(a)$. Any further solution would have $n\ge29$ and $q\ge3$, so every prime factor would have multiplicity at least three. This explains both why the result suffices for the classical equation and why the same proof stops short of our goal. A prime of multiplicity two is still allowed in a powerful number.

\subsection{Simple Factors, Primitive Factors and Uniformity}

There is a second distinction. A primitive factor records \emph{when} a prime first occurs, while a simple factor records \emph{how often} it divides the term in question. For example, $29$ first divides $190^n-1$ at $n=7$, but $29^2\mid N_7(190)$, as we check in \cref{sec:finite}. Conversely, $3\parallel N_8(2)=255$ and $\ord_3(2)=2$. At every prime length $n\ge7$, the prime in \cref{thm:ordinary} has both properties, since its order divides $n$ and is greater than one. At composite lengths the order may be a proper divisor of $n$.

For $a\ge2$ and $n\ge7$, Zsigmondy's theorem \cite{Zsigmondy} supplies a primitive prime divisor of $a^n-1$. This result fits into the theory of Lucas sequences. Extend the definition by $N_0(a)=0$ and $N_1(a)=1$. Then
\[
               N_{n+2}(a)=(a+1)N_{n+1}(a)-aN_n(a).
\]
The characteristic roots are $a$ and $1$, so the discriminant is $(a-1)^2$. Bilu, Hanrot and Voutier \cite{BHV} proved that every Lucas or Lehmer number of index greater than $30$ has a primitive divisor. Neither primitive-divisor theorem specifies its multiplicity.

Fixing the recurrence changes the question. Under $abc$, Ribenboim and Walsh \cite{RW} proved finiteness of powerful terms for a class of binary recurrences with positive discriminant. Under rational $abc$, Riasat \cite[Theorem~1.1]{Riasat} obtains simple primitive divisors for a set of indices of natural density one for each fixed nondegenerate Lucas sequence with coprime parameters. His quantitative bound also covers all sufficiently large prime indices for each such sequence.

What changes when the base varies with the length? Let $\ph$ denote Euler's totient function. Under rational $abc$, the estimate of Pineda Montoya \cite[Lemma~9.2]{Homogeneous} with second base one gives
\[
       \log W_n(a)=\ph(n)\log a+o(n\log a)
       \qquad(n\to\infty)
\]
uniformly for $a\ge2$. He also treats almost all indices in short arithmetic progressions \cite[Theorem~9.3]{Homogeneous}. For a single index the error bound above need not be smaller than the main term when $\ph(n)/n$ is small. Under a stronger height inequality uniform in the number field, his result for real Lehmer pairs \cite[Theorem~A]{Stewart} gives an error $o(\ph(n)\log a)$ for the pair $(a,1)$. Here a prime of order $n$ divides only $\Phi_n(a)$ among the factors $\Phi_d(a)$ with $d\mid n$, so its multiplicity in $\Phi_n(a)$ agrees with that in $a^n-1$. These asymptotic results leave a concrete question. At what length can we guarantee a simple prime in every base if we allow smaller orders at composite lengths? The examples and \cref{thm:ordinary} put the least such threshold at either six or seven.

\paragraph{Signed Powers and Quotients.}
At base two, $N_n(2)=2^n-1$. Erd\H{o}s \cite[p.~32]{Erdos} asked about powerful values of $2^n\pm1$ and $n!\pm1$. In work on this question, Goel \cite[Corollary~3.3]{Goel} uses a spectral height estimate to obtain a simple prime in each of $a^n\pm1$ for every $a\ge2$ and $n\ge1000$. Under either of two height comparisons, Pineda Montoya \cite[Theorem~A(a)]{Pineda} gives the full list for $2^n\pm1$. Under the Gaussian comparison, the same paper \cite[Theorem~G(b)]{Pineda} classifies the powerful repunits with $2\le a\le12$. Among lengths $n>2$ only $N_4(7)$ and $N_5(3)$ occur in that range.

For coprime integers $x>y\ge1$, Pineda Montoya rules out powerful values of $x^n\pm y^n$ for $n\ge11$ under his Hypothesis~2.1 and for $n\ge8$ under a different Hypothesis~6.1 \cite[Theorems~B(b) and~L]{Pineda}. A simple prime in $x^n-y^n$ can disappear when we divide by $x-y$. For example, $7^4-1=2^5\cdot3\cdot5^2$ has just one simple factor, $3$. It divides $7-1$, so $N_4(7)=400$ has none. This is why we compare the \emph{product} of the simple factors with the size of the denominator. The same product $P$ occurs in estimates for consecutive integers in \cite[Theorem~1.2(ii)]{Power}.

For the quotient itself, Pineda Montoya \cite[Theorem~1.1]{Homogeneous} uses a dihedral height comparison. For coprime integers $x>|y|>0$ and $n\ge12$ he obtains a prime $p\nmid x-y$ of multiplicity one or two in $(x^n-y^n)/(x-y)$. If the odd part $m$ of $n$ satisfies $\ph(m)/m>10/11$, he can take $\ord_p(x/y)=n$. The issue here is to force multiplicity one.

\paragraph{Concurrent Work.}
Using a degree-twelve cover over $\Q(\sqrt3)$, Pham \cite[Theorem~1.3]{Pham} proves that $|N_n(x)|$ has a simple prime factor for $|x|\ge2$ and $n\ge12$, assuming the independent-orders height inequality and local estimates at $2$ and $3$. He also bounds $|x|$ for possible exceptions at lengths ten and eleven. For positive bases, \cref{thm:ordinary} starts at $n=7$ and gives an odd simple prime that does not divide $a-1$. For negative bases, $|N_n(-a)|=(a^n-(-1)^n)/(a+1)$. When $n\ge9$, \eqref{eq:main} makes the product of the simple primes of the numerator greater than $a+1$, so at least one survives division.

\subsection{Proof Strategy and Inputs}

To see why an explicit threshold requires more than an asymptotic estimate, fix $n$ and let $\delta>0$. Apply the rational $abc$ inequality \cite[Theorem A]{ABC} to $1+(a^n-1)=a^n$, taking the exponent $1+\eps$ so close to one that $n/(1+\eps)>n-\delta/2$. Since $\rad(a(a^n-1))\le a(a-1)\rad(N_n(a))$, we obtain
\[
 \rad(N_n(a))\gg_{n,\delta} a^{n-2-\delta/2},
 \qquad P(N_n(a))\ge\frac{\rad(N_n(a))^2}{N_n(a)}
                  \gg_{n,\delta} a^{n-3-\delta}.
\]
For the middle inequality, a prime of exponent $e\ge1$ in $m$ has exponent $2-e$ in $\rad(m)^2/m$. Only $e=1$ gives a positive exponent. The final estimate also uses $N_n(a)<2a^{n-1}$. For fixed $n\ge4$, taking $0<\delta<n-3$ therefore rules out powerful repunits for all sufficiently large $a$. The constant depends on $n$ and $\delta$. Even the explicit constant in \cite[Theorem~A]{ABC} is too large for this estimate to cover small bases.

For the explicit bounds we use two spectral height inequalities from arithmetic tensor geometry. The single-point inequality \cite[Theorem~3.3]{Height} is the input for the signed powers. At length seven we use the independent-orders inequality and a change of coefficients \cite[Theorem~10.2 and Lemma~10.3]{Height}. The proofs below take these results and the cited local estimates as inputs. They do not use the rational $abc$ inequality or the classification of perfect powers.

\paragraph{How the Height Argument Counts Primes.}
For $C=x^n\pm y^n$, the aim is to compare two bounds for the same sum of local contributions, one for each prime. In outline, for $n\ge8$ the comparison reads
\[
 \left(\frac n6+r+f_n\right)\log x-r\log P(C)-O(1)
 \ \le\ \sum_p H_p\log p\ \le\ \frac n6\log x+O(1),
\]
where $r=5/19$ and $f_n>0$. The term $(n/6)\log x$ cancels. Dividing by $r$ leaves a coefficient $1+f_n/r$ of $\log x$ in the lower bound for $\log P(C)$. The excess over one is what allows us to divide by $x-y$.

The upper bound comes from a height inequality applied to six algebraic points. For the lower bound, primes dividing $x$ supply the positive term. A prime dividing $C$ can contribute a loss proportional to $\log p$ when its exponent is one. This dependence on the exponent is the key to the proof. We explain the inequality in \cref{sec:input}, refine the estimates at $2$ and $3$ in \cref{sec:joint}, and construct the points in \cref{sec:cover}. The exact bounds meet in \cref{sec:global}. We treat the quartic substitutions in \cref{sec:eight} and the limitations at shorter lengths in \cref{sec:short}.

\paragraph{Four Embeddings.}
At length seven we need a stronger lower bound. In \cref{sec:relative,sec:geometry} we arrange for four points to use the same direction. The gain comes from imposing their local conditions together. We estimate the individual terms in \cref{sec:local,sec:charges}, prove the joint estimate in \cref{sec:sim} and sum in \cref{sec:sum}. The finite part of the proof in \cref{sec:finite} can be read directly after the introduction. We give applications to prescribed orders in \cref{sec:orders} and details of the arithmetic in \cref{sec:checks}.

\paragraph{The Cutoff at Length Seven.}
The comparison in \cref{prop:master} gives, after discarding two nonnegative terms,
\[
 \frac{39}{68}\log W_7(a)>.07289\log a-1.778-5a^{-7/15}\qquad(a\ge512).
\]
The right side increases with $a$ and exceeds $.00134$ at $a=X$. This strict inequality explains why the sieve can stop at $X-1$.

\paragraph{Notation.}
For an integer $m\ne0$, $v_p(m)$ denotes the exponent of $p$ in $m$. We write $\one_E$ for the indicator of a condition or set $E$. All logarithms are natural. Terminating decimals in inequalities denote exact rational numbers.

\Needspace{10\baselineskip}
\section{A Spectral Height Inequality for One Point}\label{sec:input}

The inequality compares the height of an algebraic point $Q$ with how closely it approaches rational points at different primes. We call $Q$ the \emph{mark} and the chosen rational points the \emph{directions}. There is a local term $G_v$ for each place $v$ above a prime $p$. We need bounds for a coordinate $s$ measuring closeness and for its first-order coefficient $\partial s$. The formulas \eqref{eq:isolated}--\eqref{eq:comparison} explain how to combine them.

We specialize the single-point comparison of \cite[Theorem 3.3]{Height} to a constant mark and orders at most two. The first-order calculation uses \cite[Lemma 4.1]{Beal}. We use the paired estimate of \cite[Lemma 4.2(i)]{Beal} in \cref{sec:joint}.

\subsection{Heights and Local Coordinates}
Let $E/\Q$ be a finite Galois extension. The exponent $v_p$ extends to $E$, sometimes in several ways. We write $v\mid p$ for such an extension and normalize it by $v(p)=1$. Its values can be fractional. For instance, $v(\sqrt p)=1/2$ if $\sqrt p\in E$. We use $v(0)=+\infty$ and the two rules
\[
       v(st)=v(s)+v(t),\qquad v(s+t)\ge\min\{v(s),v(t)\},
\]
with equality in the second rule when the two valuations differ. An element is integral at $v$ if its valuation is nonnegative, and a unit if its valuation is zero.

Write $\Q_p$ and $E_v$ for the corresponding completions. The weights $n_v=[E_v:\Q_p]/[E:\Q]$ sum to one over $v\mid p$. For a row $X$ representing $Q\in\PP^1(E)$ and $L\in\mathrm{SL}_2(\mathbb R)$ use the height
\[
 h(Q)=\frac1{[E:\Q]}\sum_{\sigma:E\hookrightarrow\mathbb C}\log\norm{\sigma(X)L}_2
    -\sum_p\sum_{v\mid p}n_v\min_i v(X_i)\log p .
\]
The row $X=(X_1,X_2)$ represents the ratio $[X_1:X_2]$. Scaling both coordinates by the same nonzero element of $E$ leaves the height unchanged by the product formula. The second sum accounts for common factors in the two coordinates. For a coprime integer pair $(a,b)$ and $L$ the identity, it vanishes and $h([a:b])=\log\sqrt{a^2+b^2}$.

At each finite place choose rows $\alpha,\beta$ of a matrix in $\mathrm{GL}_2(\Z)$ such that $Q=[\alpha+s\beta]$ with $v(s)\ge0$. Put $S=h([\alpha])$. We only give positive weight to directions with $S\ge0$.

For example, in the basis $\alpha=(1,0)$, $\beta=(0,1)$ we have $Q=[1:s]$. When $s$ is an integer, $v(s)\ge j$ for an integer $j\ge0$ says exactly that $s\equiv0\bmod p^j$. Thus a large $v(s)$ means that $Q$ is close to $[\alpha]$ at this prime. The height $S$ measures the cost of choosing that direction.

\paragraph{The First-Order Coefficient.}
The first-order coefficient comes from the local construction of \cite{Height,Beal}. We keep the value of a lift and its first correction, discarding terms divisible by $\xi^2$. This resembles a first-order Taylor expansion, with $\xi$ playing the role of the small parameter. The rules below specify how the coefficient depends on the choice of lifts.

Write $\Cp$ for the completion of an algebraic closure of $\Q_p$. We use the ring $\Ainf=W(\OO_{\Cp^\flat})$ with Frobenius $\varphi$, evaluation $\theta$ and brackets $\br t$ from compatible systems of $p$-power roots. Put $\xi=p-\br p$, $\theta_k=\theta\varphi^k$ and $\xi_k=\varphi^{-k}\xi$. Thus $\ker\theta_k=\xi_k\Ainf$ and $\theta_k\br t=t^{p^k}$. For an algebraic $t$ write its algebraic lift in $\Ainf[1/p]/(\xi^2)$ as
\[
                \widetilde t=\br t+\xi\,\partial t .
\]
Equivalently, subtract the bracket, divide by $\xi$ and apply $\theta$ to obtain $\partial t$. For nonintegral elements we interpret brackets by inversion. For $t\ne0$ put $\partial\log t=(\partial t)/t$. We use the following rules from \cite[Lemma 4.1]{Beal}.

For compatible brackets, $\partial(tu)=t\,\partial u+u\,\partial t$ by the product rule. Changing brackets changes $\partial\log t$ by an integral element. In particular, a negative valuation of $\partial\log t$ is independent of this choice. Polynomial identities over $\Z_p$ at integral arguments differentiate modulo an integral error, also allowing a quotient by a unit. For a finite extension of $\Q_p$ the valuation group is $(1/e)\Z$, where $e$ is the ramification index. We call the extension unramified if $e=1$ and tame if $p\nmid e$. In a tame extension,
\begin{equation}\label{eq:tame}
 v(\partial\log t)\ge-1\quad(t\ne0),\qquad
 v(\partial t)\ge\max\{v(t)-1,-1+1/e\}\quad(v(t)\ge0).
\end{equation}

\subsection{The Comparison with Rational Directions}
A frequency $z$ specifies which local data to use. We call the choice at $z$ a \emph{slot}. An order-one slot uses the value alone. An order-two or \emph{double} slot also uses the first-order coefficient. Order zero omits the frequency. The profile $A$ records these choices.

Let $A(z)$ be an integer step function of compact support in $(0,\infty)$ with values $0,1,2$. Write $\mass(z)=dz/z^2$ and $R=\int A\,\mass$. Thus a single layer over $[l,h)$ has measure $1/l-1/h$. Choose weights $w=w(v)\ge0$ of finite support, in units of $\log p$. Given
\[
 v(s)\ge c\ge0,\qquad v(\partial s)\ge d,\qquad d\le c,
\]
put
\begin{equation}\label{eq:isolated}
 I_0(t)=0,\qquad I_1(t)=\min(t/2,c-t/2),\qquad
 I_2(t)=\min(t,d,2c-t).
\end{equation}
These functions give lower bounds when we consider a slot on its own. The argument $t=wz$ scales the frequency by the chosen weight. Only $I_2$ involves $d$. In particular, if $w=0$, then $I_1(0)=0$ and $I_2(0)=\min(0,d)$. A negative first-order bound can therefore affect the sum even at zero weight.

For a nonrational point $Q$ and $R>0$, define the local contribution $G_v$ by \eqref{eq:G}. The spectral height inequality then takes the form
\begin{align}
 G_v&=\frac2R\left(\int I_{A(z)}(wz)\,\mass(z)-Sw\right),\label{eq:G}\\
 \sum_p\sum_{v\mid p}n_vG_v\log p&\le 2h(Q)+\cost_A .\label{eq:comparison}
\end{align}
We may replace the isolated readings in \eqref{eq:G} by lower bounds for the corresponding joint readings.

To see the normalization, apply \cite[Theorem 3.3]{Height} to the constant mark $Q$. Its flag charge is $S$ because $S\ge0$ at positive weights. For the general bound use the positive reflection sign. Move half the scalar contacts to the right and multiply by $2/R$. The isolated readings follow from \cite[Lemma 2.4]{Height}. Our $G_v$ and $\cost_A$ are twice the quantities $g_v$ and $\Phi$ in \cite[\S4.1]{Beal}.

\subsection{Choice of the Frequency Profile}

The profile used for signed powers is
\[
              \prof(z)=\one_{[1,5)}(z)+\one_{[7/4,7/2)}(z).
\]
To motivate the endpoints, consider $n=8$ at a prime dividing $x$. When $p\ge5$ divides $x$ exactly once, \cref{lem:on} will give $c=4$, $d=3$ for two types of direction. Give them trial weights $w_0=w_1=4/3$. For a target exponent of one, the three local scores obtained from \eqref{eq:isolated} are
\[
 0,\qquad \sum_{j=0}^1 I_1(w_jz)-4/3,\qquad
 \sum_{j=0}^1 I_2(w_jz)-8/3-1 .
\]
The last two scores coincide on their initial linear pieces at $(w_0+w_1)z/2=4/3+1$, or $z=7/4$. Ending the second layer at twice this frequency ensures that no two frequencies $z$ and $2z$ both carry a double slot. We use this in \cref{sec:joint}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.50cm,y=.57cm,font=\small]
 \fill[tealblue!11] (1,0) rectangle (5,1);
 \fill[copper!14] (1.75,1) rectangle (3.5,2);
 \draw[line width=1.15pt,tealblue] (1,0)--(1,1)--(1.75,1)--(1.75,2)--(3.5,2)--(3.5,1)--(5,1)--(5,0);
 \draw[ink!60,->] (.8,0)--(5.25,0) node[right] {$z$};
 \foreach \i/\j in {1/1,1.75/{7/4},3.5/{7/2},5/5}{
 \draw[ink!60] (\i,0)--(\i,-.12) node[below] {$\j$};}
 \node[text=tealblue] at (3,.49) {first layer};
 \node[text=copper] at (2.625,1.49) {second layer};
\end{tikzpicture}
\caption{The profile $\prof$. The middle interval has measure $2/7$ for $\mass=dz/z^2$. Only this interval enters the coefficient of $\log P$ at primes $p\ge5$.}
\label{fig:profile}
\end{figure}

\paragraph{The Measure of the Second Layer.}\label{par:arch}
The profile in \cref{fig:profile} has
\[
 R=38/35,\qquad r=\frac{\mu\{z:\prof(z)=2\}}R=\frac5{19}.
\]
\paragraph{Where the Simple Primes Enter.}
Let $C=x^n\pm y^n$. For $p\ge5$ with $p\nmid x$, \cref{lem:away} will give $c=0$ and $d=-\chi/2$, where $\chi=1$ if $p\parallel C$ and $\chi=0$ otherwise. Take $w=0$. Each double slot contributes $-\chi/2$ and every other slot contributes zero. Thus the isolated bound in \eqref{eq:G} is
\[
          \frac2R\,\mu\{z:\prof(z)=2\}\left(-\frac{\chi}{2}\right)
          =-r\chi .
\]
After multiplication by $\log p$ this is exactly the term we need from $p$ in $-r\log P(C)$. The primes $2$ and $3$ require separate estimates.

\paragraph{Constants for the Two Signs.}

Write $\cost_+$ and $\cost_-$ for the constants in \eqref{eq:comparison} with positive and negative reflection signs, respectively. In general we use $\cost_+$. For a totally real mark we may use $\cost_-$, since every complex conjugation fixes the mark at every frequency in \cite[(2.4)]{Height}. We will use
\begin{align}
 K&=\tfrac12\log3+\tfrac13\log2+\cost_+<.26460,\label{eq:fees}\\
 L_+&=\tfrac12\log3+\log2+\cost_+<.72671,\qquad
 L_-=\tfrac12\log3+\log2+\cost_-<.196 .\label{eq:twofees}
\end{align}
For the argument at lengths eight and above, only the bounds \eqref{eq:fees} and \eqref{eq:twofees} will be needed. We give the formulas for a general step profile $A$ because the profile changes at length seven. Replace each frequency interval by its reciprocal interval $[l,h]$ of order $b$. Write $F(t)=t\log t$, $F(0)=0$, and $\Gamma=\gamma+\log(2\pi)$, where $\gamma$ is Euler's constant. By \cite[(2.2)--(2.4)]{Height} and \cite[\S4.2]{Beal},
\[
 R\cost_\pm=C_\infty\pm D_++\sum_p C_p^0.
\]
To compute $C_\infty$, sum the first expression over intervals and the second over pairs ordered so that $h\le l'$.
\begin{align*}
 &\tfrac12 b^2\{F(h)-F(l)-F(h-l)-(h-l)\Gamma\},\\
 &-\tfrac12bb'\{F(h'-l)-F(l'-l)-F(h'-h)+F(l'-h)\}.
\end{align*}
For $D_+$ sum over all ordered pairs, including repetitions,
\[
 \tfrac14 bb'\{F(h+h')-F(h+l')-F(l+h')+F(l+l')\}.
\]
Finally $C_p^0/\log p$ is the sum over $k\ge1$ and all ordered pairs of $bb'$ times the length of $[l,h]\cap [l'/p^k,h'/p^k]$. For $A=\prof$ only $p^k=2,3,4$ contribute. Indeed the contact at the higher frequency $z$ uses $A(z)A(z/p^k)\mass(z)$. Substitution gives \eqref{eq:fees} and \eqref{eq:twofees}, using the lower bound $\Gamma>2.41509272$ of \cite[\S4.2]{Beal}. We give the rational error bounds for this and subsequent calculations in \cref{sec:checks}.

\section{Joint Readings at Two and Three Frequencies}\label{sec:joint}

For $p=2$ or $3$, the support of $\prof$ can contain both $u$ and $pu$. Their readings depend on the same variables. Imposing one vanishing condition may therefore improve the bound for the next reading. This improvement matters for the finite range at length nine.

More precisely, the \emph{column} with base frequency $1\le u<p$ consists of the slots at $p^ku$ of order $A(p^ku)$. For example, for $p=2$ and $u=6/5$ the profile $\prof$ gives frequencies $6/5,12/5,24/5$ of orders $1,2,1$. The substitution $z=p^ku$ gives $\mass(z)=p^{-k}\mass(u)$, so these three slots carry weights $1,1/2,1/4$.

Each layer gives a linear condition on two input coordinates. To read a layer, restrict its inputs to the common kernel of all earlier readings and take the infimum of its valuation there. We call this infimum the \emph{pivot}. Each extra kernel condition can only increase the infimum. By \cite[Lemma 2.2 and (2.7)]{Height} we may order the slots as we wish, preserving the order within each slot. We may also separate groups of slots for a lower bound. For a group starting at a higher slot we transport by a power of $\varphi$ and include its common weight.

For a double slot followed by a single slot at $u,pu$, put $t=wu\le c$. By \cite[Lemma 4.2(i)]{Beal} we can replace $I_2(t)+I_1(pt)/p$ by
\begin{equation}\label{eq:J}
 J_p(t;c,d)=\min\left\{\frac t2+\frac cp,\ \frac t2+d+\frac1p,\
           \frac{3t}2+\frac2p,\ d-\frac t2+\frac{c+1}p\right\}.
\end{equation}
The more precise statement of \cite[Lemma~4.2(i)]{Beal} allows us to replace $d$ by the actual $\delta=v(\partial s)$ for a fixed bracket, even if $\delta>c$. We use this stronger form just once.

\begin{lemma}[A single slot read first]\label[lemma]{lem:first}
Suppose the orders at $u,pu$ are $1,j$ with $j\in\{1,2\}$. Assume $v(s)=c$ and $t=wu\le c$. We may add
\[
                 p^{-1}\min\{1,(c-pt)_+\}
\]
to $I_1(t)+I_j(pt)/p$, where $b_+=\max(b,0)$.
\end{lemma}

\begin{proof}
For rational $t$ use the shifted basis of \cite[\S4.3]{Beal}. With $v(r_0)=t$, remove the common bracket factor of valuation $-t/2$ at the lower slot. The two column entries become $\br{r_0}Y_1,Y_2$, with $Y_i\in\Ainf$. The first reading vanishes precisely when $r_0\theta(Y_1)+s\theta(Y_2)=0$. Since $v(s/r_0)\ge0$ and $\ker\theta=(\xi)$, this gives $Y_1=-\br{s/r_0}Y_2+\xi Z$ with $Z\in\Ainf$. Before restoring the shift, the first upper reading becomes
\[
 (s-s^p)\theta_1(Y_2)+r_0^p\theta_1(\xi)\theta_1(Z).
\]
Its valuation is at least $\min(c,pt+1)$ since $v(\theta_1\xi)=1$. The isolated value was $\min(c,pt)$, with the same shift. The second upper pivot, when present, can only increase on adding a kernel condition. The difference $\min(c,pt+1)-\min(c,pt)$ is zero for $c\le pt$, increases linearly up to one for $pt<c<pt+1$, and equals one thereafter. Multiplying by the upper weight $1/p$ gives the claimed gain. Continuity in the shift gives the real case.
\end{proof}

We can also start with the upper slot. In this order its two vanishing conditions give information about \emph{both} entries in the lower reading.

\begin{lemma}[A double slot read first]\label[lemma]{lem:reverse}
Suppose the slots at $u,pu$ have orders $1,2$. Put $t=wu$ and assume $pt\le c$. Write $\delta=v(\partial s)$ and $L=\min(pt,\delta)$. The upper slot contributes $L/p$. On its kernel the lower slot contributes at least
\begin{equation}\label{eq:reverse}
 \frac t2+\frac1p\min\{1,(pt-\delta)_+\}.
\end{equation}
When $t=0$ the last summand can be replaced by $p^{-1}\min\{1,(c-\delta)_+\}$ if $\delta\le0$. If $\delta>0$ and $t=0$, a further bound for the lower pivot is $p^{-1}\min(1,c)$.
\end{lemma}

\begin{proof}
First take rational $t$ and use $r_0,Y_1,Y_2$ as in the preceding proof. Reading the upper slot after transport by $\varphi$ gives the isolated two-layer calculation of \cite[Lemma 2.4]{Height}. Its two kernel equations give
\[
 r_0^p\theta_1(Y_1)=-s\theta_1(Y_2),\qquad
 r_0^p\theta(Z)=-(\partial s)\theta_1(Y_2)
\]
with the bracket of $s$ fixed in the transported calculation. When $\partial s=0$, use $\delta=+\infty$ and $(pt-\delta)_+=0$. Indeed, the first equation gives
$\varphi(Y_1)=-\br{s/r_0^p}\varphi(Y_2)+\xi Z$ with $Z\in\Ainf$. Substituting this identity into $\br{r_0^p}\varphi(Y_1)+\widetilde s\varphi(Y_2)$ gives the second equation on taking the coefficient of $\xi$. Thus
\[
 v(\theta_1Y_2)\ge(pt-\delta)_+,\qquad
 v(\theta_1Y_1)\ge c-pt+(pt-\delta)_+.
\]
It remains to pass from the upper evaluation $\theta_1$ to the lower evaluation $\theta$. For any $Y\in\Ainf$, the congruence $\theta_1(Y)\equiv\theta(Y)^p\bmod p$ gives
\[
                 v(\theta Y)\ge p^{-1}\min(1,v(\theta_1Y)).
\]
Indeed, $\theta(Y)^p$ is the sum of $\theta_1(Y)$ and an element of valuation at least one. Apply this bound to the two terms of $r_0\theta Y_1+s\theta Y_2$ and subtract $t/2$ for the common shift. This proves \eqref{eq:reverse} and both refinements at $t=0$. Again one passes to real shifts by continuity.
\end{proof}

\paragraph{The Two Exceptional Primes.}
We now use these two orders of elimination to estimate the terms at $3$ and $2$ that will arise when $p\nmid x$. Part (i) below treats $3$. Parts (ii) and (iii) treat the two cases at $2$, according to the parity of $y$.

For the rest of this section take $A=\prof$, $R=38/35$ and $r=5/19$. Write $b_0=7/4$, $b_1=7/2$. The following estimates concern a single place and the quantity $G_v$ of \eqref{eq:G}. The parameter $\chi$ may be any number in $[0,1]$ in part (i) of the next lemma, and is either zero or one in part (iii).

\begin{lemma}\label[lemma]{lem:off}
The following lower bounds hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $p=3$ with $v(s)\ge1/2$, $d=-1/2-\chi/2$, zero weight gives $G_v\ge-.097-r\chi$.
\item At $p=2$ with $c=0$, $d=-1$, zero weight gives $G_v\ge-.066$.
\item At $p=2$ with $v(s)=1/2$, $d=-1-\chi/2$ and $S=\tfrac14\log(4/3)$, the weight $w=1/8$ gives $G_v\ge.063-r\chi$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (i).} At $3$ the isolated bound is $-r(1+\chi)$. Each double slot with frequency in $[3,b_1)$ has a single slot below it. The upper slot and the lower slot together contribute at least $(d+1)/3$ per unit of lower measure. For $\delta\le0$, \cref{lem:reverse} gives $(\delta+\min(1,1/2-\delta))/3=\min(\delta+1,1/2)/3\ge(d+1)/3$. For $\delta>0$ the upper contribution is zero and the lower one is at least $1/6\ge(d+1)/3$. Each single upper slot on $[b_1,5)$ gives a gain of at least $1/2$ in upper measure by \cref{lem:first}, applied with $c=v(s)$. The improvement is therefore
\[
        \frac2R\left(\frac13-\frac1{b_1}
                +\frac12\left(\frac1{b_1}-\frac15\right)\right).
\]
This proves (i).

\emph{Part (ii).} At $2$, for $1\le u<b_0$ read the double slot at $2u$ followed by the single slot at $u$. At zero weight their sum is nonnegative by \cref{lem:reverse} since $\delta\ge-1$. If $4u$ is present, separate it. For $b_0\le u<2$ use $J_2(0;0,-1)=-1/2$. Thus $G_v\ge-(1/b_0-1/2)/R$, giving (ii).

\emph{Part (iii).} Set $t=u/8$. On $[1,b_0)$ we have $2t\le1/2$. The pair at $u,2u$ contributes at least $t/2-\chi/4$ by \eqref{eq:reverse}. On $[1,5/4)$ the third slot at $4u$ allows a better bound. Read the slots in order $2u,4u,u$. Using \eqref{eq:J} on the first two and \eqref{eq:reverse} on the last gives
\begin{equation}\label{eq:triple}
 \frac12J_2(2t;1/2,\delta)+\frac t2+
        \frac12\min(1,(2t-\delta)_+)\ \ge\ \frac14-\frac{\chi}{4}.
\end{equation}
In fact the lower slot still satisfies both kernel conditions from the double slot. For the inequality, write $h=\min(1,(2t-\delta)_+)$. Then $\delta+h\ge-\chi/2$. The four entries of the minimum after addition are
\[
 t+1/8+h/2,\quad t+1/4+(\delta+h)/2,\quad
 2t+1/2+h/2,\quad 3/8+(\delta+h)/2 .
\]
Use $t\ge1/8$. On $[b_0,2)$ use \eqref{eq:J} directly with $d=-1-\chi/2$. The losses containing $\chi$ integrate to $r\chi$, since
$(1-1/b_0)/2+1/b_0-1/2=1/b_0-1/b_1$. The remaining lower bound is
\[
 \frac2R\left\{\frac1{20}+\int_{5/4}^{b_0}\frac{wu}{2}\mass(u)
 +\int_{b_0}^{2}\min\left(\frac{wu}2-\frac12,-\frac{wu}2-\frac14\right)\mass(u)-Sw\right\}>.063 .
\]
This proves (iii).
\end{proof}

\section{Six Marks for a Signed Power}\label{sec:cover}

Fix $x>y\ge1$ coprime, $B=x^n$, $C=B+\eps y^n$ and $\eps=\pm1$. Initially $n\ge8$. We will also use the same formulas with $y=1$ at lengths three, six and seven under the conditions in \cref{sec:short}, and for two quartic substitutions in \cref{sec:eight}.

We use the six rational directions, the change of coordinates and the metric of \cite[\S\S3.1--3.2]{Beal}. We check the height and local estimates for both signs here.

The construction must do two things. At $p\mid x$ we want our points to approach rational directions to a precision proportional to $n v_p(x)$. At $p\mid C$ we want their first-order coefficients to detect whether $v_p(C)=1$. The square roots in the following formula serve these two purposes. Take positive real square roots in
\[
 t_0=\frac{\sqrt B}{\sqrt C},\qquad
 U^6=\frac{1+t_0}{1-t_0}=\frac{(\sqrt C+\sqrt B)^2}{\eps y^n}.
\]
The relation to the cover $D$ of \cite[\S3.1]{Beal} is easiest to see by writing $-\eps y^n=B+(-C)$. In its defining equations take $r=t_0$, so $r^2=-B/(-C)$. Then $V=U^2$ satisfies $V^3=(1+r)/(1-r)$. We work with the six values of $U$ for the chosen $t_0$.

For $p\mid x$ we have $v(t_0)=n v_p(x)/2$ and $U^6-1=2t_0/(1-t_0)$. Thus we should look for our directions among the images of the sixth roots of unity. The map below makes these images rational.

Use all six roots $U$. Equivalently $U^3=\eta(\sqrt C+\sqrt B)$ with $\eta^2=1/(\eps y^n)$. Let $\zeta$ be a primitive cube root of unity, $\rho=\zeta-\zeta^2$, and set
\begin{equation}\label{eq:mark}
 X(U)=(1-U,\zeta-\zeta^2 U),\qquad Q_U=[X(U)],\qquad
 LL^{\mathsf T}=\frac2{\sqrt3}\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix}.
\end{equation}
Take $L$ of determinant one. Use a common finite Galois extension containing all the data. Complex conjugation carries $Q_U$ to $Q_{1/\overline U}$. Since $|U|>1$ and the linear fractional map is injective, the marks are nonrational. This verifies the hypothesis of \eqref{eq:comparison} for each mark separately.

\subsection{Height and Rational Directions}
The linear map taking $(1,U)$ to $X(U)$ can introduce a common factor in the two coordinates. To account for it, write
\[
 e_v(U)=\min_i v(X_i(U))-\min(0,v(U)).
\]
From $X_2(U)=\zeta^2(1-U)+\rho$ we get $e_v=0$ unless $v\mid3$ and $v(U)=0$, in which case $e_v=\min(1/2,v(1-U))$. A bar below denotes the average over all six roots at a fixed place. Define
\[
 H_p=\sum_{v\mid p}n_v\ \overline{G_v+2e_v(U)}.
\]

\begin{lemma}\label[lemma]{lem:height}
With the preceding notation,
\begin{equation}\label{eq:height}
 \sum_p H_p\log p\le \frac n6\log x+K+\ddelta,\qquad
 \ddelta=
 \begin{cases}
  1/(6B)+B^{-1/3},&y=1,\\
  \log(1+3^{1/3})-\tfrac13\log 2,&y>1 .
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The squared norm of $X(U)L$ is $\sqrt3(1+|U|^2)$. At every embedding the modulus of $U$ is $\lambda$ or $\lambda^{-1}$, where
\[
              \lambda=\left(\frac{\sqrt C+\sqrt B}{y^{n/2}}\right)^{1/3}.
\]
Use $1+|U|^2=|U|(\lambda+\lambda^{-1})$ and the product formula for $U$. This gives the exact identity
\[
 2h(Q_U)+2\sum_{p,v\mid p}n_v e_v(U)\log p
 =\tfrac12\log3+\log(\lambda+\lambda^{-1})
      +\sum_{p,v\mid p}n_v|v(U)|\log p .
\]
The two integral factors $\sqrt C\pm\sqrt B$ have product $\eps y^n$. Hence $|v(U)|\le nv(y)/6$. Consequently the last sum is at most $(n/6)\log y$. Put $T=(\sqrt C+\sqrt B)^{1/3}$, so $\lambda=T/y^{n/6}$. The last two terms together are bounded by
\[
      \log(\lambda+\lambda^{-1})+\tfrac n6\log y
             =\log(T+y^{n/3}/T).
\]
For general $y$, $x^{n/6}\le T\le 3^{1/3}x^{n/6}$. For $y=1$ use $T\le 2^{1/3}(B+1)^{1/6}$ and $\log(1+T^{-2})\le B^{-1/3}$. Now average \eqref{eq:comparison}.
\end{proof}

We now replace $U$ in \eqref{eq:mark} by each sixth root of unity $\omega$. For example, $\omega=1$ gives $[0:\rho]=[0:1]$. The table lists primitive representatives up to sign. We call the two groups types $0$ and $1$, according to the sign of $\omega^3$. The norms in \eqref{eq:mark} give their heights.
\begin{center}
\begin{tabular}{cclc}
\toprule
$j$&$\omega^3$&Primitive rows&$S_j$\\
\midrule
0&$1$&$(0,1),(1,-1),(1,0)$&$\tfrac14\log(4/3)$\\
1&$-1$&$(2,-1),(1,1),(1,-2)$&$\tfrac14\log12$\\
\bottomrule
\end{tabular}
\end{center}
For a unit $U$ a positive value of
\begin{equation}\label{eq:distance}
                     v(U-\omega)+v(\rho)-e_v(U)-e_v(\omega)
\end{equation}
is precisely $v(s)$ in a unimodular basis starting with the corresponding row. Indeed the determinant of $X(U),X(\omega)$ is $\rho(\omega-U)$. On dividing both rows by scalars of their minimum valuations we obtain two primitive rows with positive determinant valuation, so the coefficient of the first basis row is a unit.

\subsection{Places Dividing the Base}

The next table contains all the inputs for \eqref{eq:G} at a prime dividing $x$. The column $c$ measures closeness, $d$ bounds the first-order coefficient from below, and $2e_v(U)$ is the correction in $H_p$. The first row gives the basic calculation. At $2$ and $3$ some sixth roots coincide after reduction, so we separate them before applying \eqref{eq:distance}.
\begin{lemma}\label[lemma]{lem:on}
Let $m=v_p(B)\ge4$. There are three marks of each type $j$, and we may use the following data. In each case $v(s)=c$.
\[
\begin{array}{c|ccc}
p & c&d&2e_v(U)\\ \hline
p\ge5&m/2&c-1&0\\
2,\ m\ \text{even}&m/2&c-1&0\\
2,\ m\ \text{odd}&m/2&c-2&0\\
3&m/2-3/2+j&c-1&1-j
\end{array}
\]
\end{lemma}

\begin{proof}
Here $v(t_0)=m/2$ and $U^6-1=2t_0/(1-t_0)$. For $p\ge5$ the six reductions are distinct. In the product $U^6-1=\prod_{\omega^6=1}(U-\omega)$ exactly one factor has positive valuation, so it accounts for the whole valuation of the product. Thus $v(U-\omega)=m/2$ for the nearest root. All six roots $U$ lie in a tame extension by the quadratic construction and simple-root lifting. Use \eqref{eq:distance} and \eqref{eq:tame}.

At $3$ we separate the two signs first, then rescale to distinguish the three cube roots for each sign. Choose $\sigma=\pm1$ such that $v(\sigma U^3-1)=m/2$. Put $Y=(\sigma U-1)/\rho$. Since $\rho^2=-3$,
\[
          Y^3-\rho Y^2-Y=(\sigma U^3-1)/\rho^3 .
\]
The right side has valuation $m/2-3/2>0$. In the tame field generated by $\rho$ and $U^3$ the three residue roots are simple. Comparing the lifts with the three lifts for right side zero gives $v(U-\omega)=m/2-1$ for a unique nearest $\omega$ of the prescribed type. Indeed the divided difference at two lifts of the same residue root is a unit. For $j=0$, both $e_v$ terms in \eqref{eq:distance} equal $1/2$. For $j=1$ both vanish. Apply \eqref{eq:tame} once more.

At $2$ the valuations of $U^3+1$ and $U^3-1$ sum to $1+m/2>2$. Their difference as elements is $2$, so the smaller valuation is one and the larger is $m/2$. The three cube roots in each group are distinct in reduction. The nearest $\omega$ gives $v(U-\omega)=m/2$, and the other five distances have valuation at most one. Each type occurs three times.

We need a separate derivative estimate at $2$. Since $t_0^2$ is rational and $\partial\log(t_0^2)=2\partial\log t_0$ for compatible brackets, $v(\partial\log t_0)\ge-2$ by the product rule and \eqref{eq:tame}. For even $m$ write $t_0=2^{m/2}\sqrt u$ with $u$ a rational 2-adic unit. The derivative of $u$ is integral, whence $v(\partial\log\sqrt u)\ge-1$ and the bound improves to $-1$. In either case $\partial t_0$ is integral. The same logarithmic bound therefore holds for $U^6-1=2t_0/(1-t_0)$.

Also $(\eta\sqrt C)^2=1+B/(\eps y^n)$ is $1$ modulo $8$, so $\eta\sqrt C$ belongs to $\Q_2$. As $v(\partial(\eta\sqrt B))\ge m/2-2$, the cubic equation gives $v(\partial U)\ge0$. The sixth roots of unity are unramified at 2, and every other factor $U-\omega'$ has logarithmic derivative of valuation at least $-1$. Remove these five factors from $U^6-1$ by the product rule. The local parameter $s$ is $U-\omega$ times an unramified unit divided by an integral linear expression in $U$ with unit value. These extra terms preserve the asserted logarithmic bound.
\end{proof}

\subsection{Places Away from the Base}

If $p\nmid x$, there is no positive term proportional to $v_p(x)$ to seek. We need to bound how much the prime can subtract. The distinction between $\ell=1$ and $\ell\ge2$ in the following lemma is what singles out simple factors of $C$.
\begin{lemma}\label[lemma]{lem:away}
Suppose $p\nmid x$, and put $\ell=v_p(C)$ and $\chi=\one_{\ell=1}$. The following data are available.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $p\ge5$ take $c=0$, $d=-\chi/2$.
\item At 3 one can take $v(s)\ge1/2$ and $d=-1/2-\chi/2$.
\item At 2 with $y$ odd one can take a type-zero direction with $v(s)=1/2$ and $d=-1-\chi/2$. With $y$ even one can take $c=0$, $d=-1$.
\end{enumerate}
In these cases $e_v(U)=0$.
\end{lemma}

\begin{proof}
First suppose $p\nmid y$. The elements $\eta,\sqrt B,U$ are units. At $p\ge5$ the first two are unramified. If $\ell$ is even, $\sqrt C$ is a power of $p$ times the square root of a unit, so it lies in an unramified extension and its derivative is integral by \eqref{eq:tame}. If $\ell$ is odd, the same estimate in a tame quadratic extension gives
\[
                    v(\partial\sqrt C)\ge \ell/2-1 .
\]
The lower bound is $-1/2$ for $\ell=1$ and positive for odd $\ell\ge3$. Thus $v(\partial\sqrt C)\ge-\chi/2$ in every case. Differentiating $U^3=\eta(\sqrt C+\sqrt B)$ introduces only a unit denominator $3U^2$. Taking a unit denominator in \eqref{eq:mark} proves (i) in this case.

At 3 the same argument gives $v(\partial U)\ge-1-\chi/2$. Also $U^6-1=2\sqrt B/(\sqrt C-\sqrt B)$ is a unit. Use
\[
             s=\frac{X_2(U)}{X_1(U)}-1
              =\zeta^2-1+\frac{\rho}{1-U}.
\]
Both summands have valuation at least $1/2$. Their coefficients lie in a tame quadratic extension and the factor multiplying $\partial U$ has valuation $1/2$. This proves (ii).

At 2 we have $\ell\ge1$. The derivatives of the unit square roots have valuation at least $-1$ and $v(\partial\sqrt C)\ge\ell/2-2$ by squaring. Thus $v(\partial U)\ge-1-\chi/2$. Since $v(U^6-1)=1$, both $U^3\pm1$ have valuation $1/2$. Use the unique cube root of unity congruent to $U$ in the residue field and apply \eqref{eq:distance}. Changing to this type-zero basis uses a unit denominator.

It remains to consider $p\mid y$, where $n\ge8$. Replace $U$ by $V=U$ or $U^{-1}$ with $v(V)>0$, interchanging $\zeta,\zeta^2$ in the row if necessary. Put $k=nv_p(y)$. The two factors $\sqrt C\pm\sqrt B$ have valuations $0,k$ at odd primes and $1,k-1$ at 2, by their product and difference. Thus $v(V)=k/6$ at odd primes and $(k-2)/6$ at 2.

At $p\ge5$ the radical extension is tame and $\partial V$ is integral. At 3 use the factor of valuation zero in the expression for $V^{\pm3}$, divided by a square root of $\eps y^n$. Its numerator has integral derivative and the denominator has logarithmic derivative of valuation at least $-1$. Hence $v(\partial\log V)\ge-2$. This suffices in the formula for $s$ above, with $V$ in place of $U$.

At $2$ the factor of valuation one has derivative of valuation at least $-1$, and the square-root denominator has logarithmic derivative of valuation at least $-2$. Division by 3 costs nothing. Thus $v(\partial V)\ge(k-2)/6-2\ge-1$ as required.
\end{proof}

\section{The Global Estimate for Signed Powers}\label{sec:global}

Take $A=\prof$ and $n\ge8$ throughout this section. By \cref{lem:height} we already have an upper bound for $\sum_p H_p\log p$. We will match it with a lower bound by estimating $H_p$ at each prime. For $p\mid x$ we use $m=nv_p(x)$ and weight $w_j$ for a direction of type $j$. The first rows of \cref{tab:M} cover selected values of $m$. These rows include the correction $2e_v$ and the average over the six roots. To pass to larger values of $m$ we use the last row. It gives the effect of the increment $(\Delta c,\Delta d)=(1/2,1/2)$ for both types, without any height correction.

\begin{table}[ht]
\centering
\caption{Lower bounds for $H_p$ at $p\mid x$ using $\prof$. The symbol $*$ denotes the paired calculation in \eqref{eq:ninepair}.}\label{tab:M}
\begin{tabular}{ccrrr}
\toprule
$m$&$p$&$w_0$&$w_1$&strict lower bound\\
\midrule
8&$\ge5$ or $2$&1.588&1.079&1.598198\\
8&3&1.030&.922&1.51495\\
9&$\ge5$&1.799&1.237&1.82907\\
9&3&1.177&1.079&1.75674\\
9&2&1.913&1.045&1.50280\\
$9^*$&2&1.213&.978&1.8675\\
18&2&3.668&2.718&3.839\\
27&2&5.475&3.908&5.684\\
\midrule
$\Delta m=1$&all&.205&.156&.2173\\
\bottomrule
\end{tabular}
\end{table}

For each isolated row apply \eqref{eq:G} with the entries of \cref{lem:on}. For example, if $n=9$, $p\ge5$ and $p\parallel x$, the row $m=9$ gives
\[
       H_p>1.82907>9/6+5/19+.0659 .
\]
The three summands on the right will account for the height, division by the denominator and the remaining positive exponent, respectively.

At $p=2$ the two rows for $m=9$ show the effect of reading slots together. To obtain the starred row, take $p=2$, $c=9/2$, $d=5/2$. For each weight $w$ replace the integral in \eqref{eq:G} by
\begin{align}
 &\int_1^{b_0} I_1(wz)\mass(z)+\int_{b_0}^2 J_2(wz;c,d)\mass(z)\notag\\
 &\quad+\int_2^{b_1}\left(I_2(wz)+\min\{1,(c-wz)_+\}\right)\mass(z)
      +\int_4^5 I_1(wz)\mass(z).\label{eq:ninepair}
\end{align}
The term on $[2,b_1)$ uses \cref{lem:first} with $u=z/2$. The term on $[b_0,2)$ accounts for the upper slots in $[b_1,4)$, with $wu\le c$. We read $[4,5)$ separately. These groups have disjoint slots. For each row of the table subtract $S_j w_j$, multiply by $2/R$, add $2e_v$ and average over $j=0,1$.

\begin{lemma}\label[lemma]{lem:linear}
Put
\[
 f_8=.00168,\qquad f_n=.0659+.0506(n-9)\quad(n\ge9),\qquad
 h_n^*=\frac n6+r+f_n .
\]
With $\chi_p=\one_{p\parallel C}$ we may take
\begin{equation}\label{eq:localglobal}
 H_p\ge h_n^* v_p(x)-r\chi_p-\lambda_p,\qquad
 \lambda_2=.327,\quad\lambda_3=.097,\quad\lambda_p=0\quad(p\ge5).
\end{equation}
For $y=1$ the following replacements are valid.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $n=9$ take $\lambda_2=-.038$.
\item At $n=8$ take $\lambda_2=0$ for even $x$ and $\lambda_2=-.063$ for odd $x$. In addition, for each odd $p\mid x$ one may add $.14(v_p(x)-1)$ to the lower bound.
\end{enumerate}
\end{lemma}

\begin{proof}
For $p\nmid x$ apply \cref{lem:away,lem:off}. At $p\ge5$ zero weight gives precisely the lower bound $-r\chi_p$ from the isolated calculation.

For $p\mid x$ write $e=v_p(x)$ and $m=ne$. The isolated functions are minima of linear forms in $(c,d,w)$, so they are superadditive. Indeed for any finite collection of linear forms $L_i$,
\[
 \min_i L_i(u+v)\ \ge\ \min_i L_i(u)+\min_i L_i(v).
\]
The inequality survives integration and subtraction of the linear term $S_jw_j$. Adding the increments in the last row of \cref{tab:M} thus increases the available lower bound by more than $.2173$ per unit of $m$. At 2 one may always use the weaker choice $d=c-2$ and use $d=c-1$ throughout a progression of even orders.

At $n=8$, all $m$ are even. Start at $8$ and use $8\cdot .2173>h_8^*+.14$. At $n\ge9$ start at $9$ and note
\[
 .2173>1/6+.0506,\qquad 9\cdot .2173>h_9^*.
\]
Thus the first $n-9$ increments pay for the increase from $h_9^*$ to $h_n^*$, and each subsequent block of $n$ pays for another $h_n^*$. The losses at 2 and 3 are incurred only once. This proves \eqref{eq:localglobal}.

At $n=9$, $p=2$ and $e=1$ use the starred row. For $e=2$ use the row for $m=18$. For $e\ge3$ start at $27$ with the weaker derivative bound and add increments. Indeed $1.8675>h_9^*+.038$, $3.839>2h_9^*+.038$ and $5.684>3h_9^*+.038$. The paired calculation is never extrapolated. This proves the refinements.
\end{proof}

\begin{proof}[Proof of \cref{thm:quant}]
Multiply \eqref{eq:localglobal} by $\log p$ and sum. The prime factorizations of $x$ and $C$ give
\[
 \sum_p v_p(x)\log p=\log x,\qquad
 \sum_p \chi_p\log p=\log P(C).
\]
Only $2$ and $3$ contribute to the sum of the $\lambda_p$ terms. Compare the result with \cref{lem:height} and cancel $(n/6)\log x$ on both sides. We obtain
\begin{equation}\label{eq:master}
 (r+f_n)\log x
 <r\log P(C)+.26460+\ddelta+\lambda_2\log2+.097\log3 .
\end{equation}
For $y>1$ the constant after division by $r$ is below $4.8$, since $3^{1/3}<1.443$. For $y=1$ it is below $2.8$. Indeed for $n\ge9$ use $B\ge512$, while for $n=8$ use $B\ge256$ and $\lambda_2\le0$. Finally
\[
             1+f_n/r>\alpha_n
\]
by $r=5/19$. This proves \eqref{eq:quant}, including its improvement at $y=1$, and hence \eqref{eq:quot}.
\end{proof}

\begin{proof}[Proof of \cref{thm:ordinary} for $n\ge9$]
For $x=a$ and $y=1$, put
\[
 K(n)=.26460+.097\log3+
 \begin{cases}-.038\log2,&n=9,\\ .327\log2,&n\ge10.\end{cases}
\]
Our target is $\log P(a^n\pm1)>\log a+\log(1+1/a)$. Subtracting $r\log a$ from both sides of \eqref{eq:master} shows that it suffices to have
\begin{equation}\label{eq:cut}
 f_n\log a>K(n)+\frac1{6a^n}+a^{-n/3}+\frac r a .
\end{equation}
Here $\log(1+1/a)<1/a$. The left side increases and the right side decreases in $a$, with the same monotonicity in $n$ for $n\ge10$. Substitution at the first length in each column gives the following sufficient lower bounds for $a$.
\begin{center}\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{c|rrrrrrrrrrr}
\toprule
$n$&9&10&11&12&13&14&15&16--17&18--20&21--28&$\ge29$\\
\midrule
$A_n$&198&180&40&18&11&8&6&5&4&3&2\\
\bottomrule
\end{tabular}
\end{center}
For each $9\le n\le28$ we still have $A_n-2$ bases to test for each sign. The resulting $2\sum_{n=9}^{28}(A_n-2)=934$ signed values satisfy \eqref{eq:main} by the finite calculation of \cref{sec:checks}. This proves both signs. The quotient assertions follow by the argument after the theorem.
\end{proof}

\section{Length Eight by Two Quartic Substitutions}\label{sec:eight}

The estimate for $n=8$ in \cref{thm:quant} leaves a large finite range. Instead we use the factors of the quotient to form a difference of fourth powers. The aim is to arrange that all its simple primes come from just one factor of the quotient.

Let $a>b>0$ be coprime integers. Define
\[
 g=\gcd(a^2+b^2,a^2-b^2)\in\{1,2\},\quad
 X=\frac{a^2+b^2}{g},\quad Y=\frac{a^2-b^2}{g},\quad
 Z=\frac{a^4+b^4}{g}.
\]
Then $X>Y>0$ are coprime, $X,Z$ are odd, and $3\nmid X$. The integer $g$ is two precisely when $a,b$ are both odd. The key identities are
\begin{equation}\label{eq:change}
 X^4-Y^4=\frac{8}{g^3}a^2b^2 Z,\qquad
 \frac{a^8-b^8}{a-b}=(a+b)(a^2+b^2)(a^4+b^4).
\end{equation}
The three factors on the right have pairwise coprime odd parts. Indeed, modulo an odd prime dividing an earlier factor, each later factor is twice a power of $b$. Consequently, with $W$ denoting the product in \eqref{eq:eightmain},
\begin{align}
 W&=P_{\odd}(a+b)P(X)P(Z),\qquad
 P(X^4-Y^4)=P(Z),\label{eq:W}\\
 P(Y)&\le\frac{a-b}{g}P_{\odd}(a+b).\label{eq:PY}
\end{align}
For the second equality in \eqref{eq:W} use $\gcd(ab,Z)=1$ and the fact that $2$ has order either zero or at least five in $X^4-Y^4$. For \eqref{eq:PY}, note that $Y$ is odd for $g=1$ and $4\mid Y$ for $g=2$.

The equality $P(X^4-Y^4)=P(Z)$ is useful because it lets us estimate the last factor in $W$ by the same method as before. Switching the two fourth powers changes only the sign of their difference, but changes which primes give a positive contribution to the height comparison.

We use the two choices $(B,C)=(X^4,X^4-Y^4)$ and $(Y^4,Y^4-X^4)$ in \eqref{eq:mark}. The first is effective when $a,b$ are comparable. The second supplies the saving for $b$ small through the negative reflection term.

\subsection{The Two Height Estimates}

\begin{lemma}\label[lemma]{lem:orient}
Write $U^3=(\sqrt C+\sqrt B)/(i T^2)$ up to sign, where $B=S^4$ and $C=S^4-T^4$. Retain $H_p$ from \cref{sec:cover}. For $(S,T)=(X,Y)$ and $(Y,X)$, respectively, we have
\begin{align}
 \sum_p H_p\log p&<\tfrac23\log(a^2/g)+.72671-\one_{g=2}\tfrac13\log2,\label{eq:forward}\\
 \sum_p H_p\log p&<\tfrac23\log X+.196.\label{eq:reverseht}
\end{align}
\end{lemma}

\begin{proof}
For $S=X$ the marks are nonrational by the same modulus argument as in \cref{sec:cover}. For $S=Y$ we take $\sqrt C=i\sqrt{X^4-Y^4}$. Every conjugate of $U$ now has modulus one. The conjugation formula for \eqref{eq:mark} shows that every conjugate of $Q_U$ is real.

It remains to check nonrationality in the second case. If $Q_U$ were rational, inversion of the linear fractional transformation would put $U$ in $\Q(\zeta)$. But the imaginary part of $U^3$ is $\pm Y^2/X^2$, a nonzero rational, whereas imaginary parts in $\Q(\zeta)$ lie in $\sqrt3\,\Q$. Thus these marks are nonrational and totally real.

In the height identity of \cref{lem:height} the finite term becomes
\[
          \sum_{p,v\mid p}n_v|v(U)|\log p
           =\tfrac23\log T-\one_{2\mid T}\tfrac13\log2 .
\]
Indeed at $p\mid T$ the valuations of $\sqrt C\pm\sqrt B$ are $0,4v_p(T)$ for odd $p$, and $1,4v_2(T)-1$ at 2. At all other places $U$ is a unit.

When $S=X$, set $M=a^2/g$ and $u=b^2/a^2$. Thus $X=M(1+u)$ and $Y=M(1-u)$. Put
\[
 s=T^{2/3}(\lambda+\lambda^{-1})
   =\big(X^2+\sqrt{X^4-Y^4}\big)^{1/3}
    +\big(X^2-\sqrt{X^4-Y^4}\big)^{1/3}.
\]
Call the two cube roots $u_1,u_2$. Their product is $Y^{4/3}$, so $s\ge2Y^{2/3}$ by the arithmetic--geometric mean inequality. Expanding $s^3=u_1^3+u_2^3+3u_1u_2s$ gives
$f(s)=0$ for $f(x)=x^3-3Y^{4/3}x-2X^2$. Since $f^\prime(x)=3(x^2-Y^{4/3})$, this polynomial increases strictly on $[2Y^{2/3},\infty)$. At $2M^{2/3}$ we have
\[
 \frac{f(2M^{2/3})}{2M^2}
   =4-3(1-u)^{4/3}-(1+u)^2
   \ge 4-3(1-u)-(1+u)^2=u(1-u)>0.
\]
Thus $s<2(a^2/g)^{2/3}$, which gives the first bound with the stated correction at $2$.
For $S=Y$ we have $\lambda=1$ and $T=X$. Use $L_+$ for the first choice and $L_-$ for the second in \eqref{eq:twofees}.
\end{proof}

\subsection{Local Gains for the Substitutions}
We now bound the same sums from below. The constant $\beta$ will multiply the logarithm of the chosen base $S$, and $\tau$ bounds the cost of simple primes of the other factor. Since $X$ and $Y$ are quadratic in $a,b$, the coefficient of $\log a$ left after we put $b=ta$ will be $\kappa$. Put
\[
 \beta=.79908,\qquad \tau=2r/3,\qquad
 \kappa=2\beta-4/3-\tau>.08938 .
\]
\begin{proposition}\label[proposition]{prop:local8}
With $W$ as in \eqref{eq:W}, the two choices in \cref{lem:orient} give the bounds
\begin{align}
 \beta\log X &< \tfrac23\log(a^2/g) +\tau\log((a-b)/g)
                         +r\log W+E_+(g),\label{eq:plusest}\\
 \beta\log Y &< \tfrac23\log X +\tau\log((a-b)/g)
                         +r\log W+E_-(g),\label{eq:minusest}\\
 E_+(g)&=.72671+.097\log3+
 \begin{cases}-.063\log2,&g=1,\\(.066-1/3)\log2,&g=2,\end{cases}\notag\\
 E_-(g)&=.196+.118\log3-\one_{g=1}\,.063\log2.\notag
\end{align}
\end{proposition}

\begin{proof}
Since $S,T$ are coprime, the primes fall into three groups. Those dividing $S$ give the positive term on the left, those dividing $T$ may cost a multiple of $\tau$, and the remaining primes include the simple factors of $Z$.

First consider $p\mid S$ and put $e=v_p(S)$. Here $v_p(B)\ge4$ and $C-B$ is a rational $p$-adic unit, so the argument of \cref{lem:on} applies to both signs of $C$. For $e=1$ the additional isolated rows at $m=4$ are
\begin{center}
\begin{tabular}{crrr}
\toprule
$p$&$w_0$&$w_1$&strict lower bound for $H_p$\\
\midrule
$\ge5$&.883&.441&.62488\\
3&.294&.243&.50776\\
\bottomrule
\end{tabular}
\end{center}
The case $p=2,e=1$ cannot occur. For $e\ge2$ use the rows at $m=8$ and then the increment in \cref{tab:M}. Since $4\cdot.2173>\beta$, this gives
\begin{equation}\label{eq:quarticbase}
 H_p\ge \beta e-\tau\one_{e=1}-.118\one_{p=3}.
\end{equation}
The last deduction can only occur for $S=Y$.

For $p\mid T$ let $e=v_p(T)$ and use $V=U^{\pm1}$ of positive valuation, as in \cref{lem:away}. For $p\ge5$, $v(V)=2e/3$ in a tame extension. Thus $v(\partial V)\ge-1/3$ for $e=1$ and is nonnegative otherwise. Zero weight gives $H_p\ge-\tau\one_{e=1}$. At 3 the estimate $v(\partial\log V)\ge-2$ gives
\[
 v(\partial s)\ge\min(-1/2,\,1/2+2e/3-2)
                 \ge-1/2-\tfrac13\one_{e=1}
\]
in the coordinate used in \cref{lem:away}(ii). Use \cref{lem:off}(i) with $\chi=(2/3)\one_{e=1}$ to obtain $H_3\ge-.097-\tau\one_{e=1}$. If $2\mid T$, then $T=Y$ and $4v_2(T)\ge8$. The last argument of \cref{lem:away} applies unchanged and \cref{lem:off}(ii) gives $H_2\ge-.066$.

Finally, at $p\nmid ST$ the local proof of \cref{lem:away} applies to both signs of $C$, since all its square-root estimates are local. At $p\ge5$ use $-r\one_{p\parallel C}$, and at $3$ use $-.097-r\one_{3\parallel C}$. At 2 this case occurs precisely for $g=1$, when $v_2(C)\ge5$. Thus \cref{lem:off}(iii) gives $H_2\ge.063$.

Sum these estimates in \eqref{eq:forward} and \eqref{eq:reverseht}. In both orientations the total cost of simple primes, before the special constants at 2 and 3, is at most
\[
 \tau\log P(X)+\tau\log P(Y)+r\log P(Z)
       \le\tau\log((a-b)/g)+r\log W
\]
by \eqref{eq:W}--\eqref{eq:PY} and $\tau<r$. This proves the claim.
\end{proof}

To compare the two inequalities, separate the size $a$ of the pair from its ratio $t=b/a$. Then
\[
     X=a^2(1+t^2)/g,\qquad Y=a^2(1-t^2)/g,\qquad a-b=a(1-t).
\]
The constants satisfy
\[
 E_+(g)+(\beta-2/3-\tau)\log g<.790,\quad
 E_-(g)+(\beta-2/3-\tau)\log g<.296 .
\]
In \eqref{eq:plusest} the height term is $\tfrac23\log(a^2/g)$. Thus $\log(1+t^2)$ enters only through $\beta\log X$ on the left. In \eqref{eq:minusest} the height term is $\tfrac23\log X$. Substituting $X,Y$ gives
\begin{equation}\label{eq:envelope}
 \kappa\log a < r\log W+\min\{A(t),B(t)\},
\end{equation}
where
\begin{align*}
 A(t)&=.790-\beta\log(1+t^2)+\tau\log(1-t),\\
 B(t)&=.296-(\beta-\tau)\log(1-t^2)-\tau\log(1+t)
                                      +\tfrac23\log(1+t^2).
\end{align*}
The minimum in \eqref{eq:envelope} lets us choose the better bound at each $t$. The function $A$ decreases on $[0,1)$. The second derivatives of $-\log(1-t^2)$, $-\log(1+t)$ and $\log(1+t^2)$ are nonnegative there. Thus $B$ is convex, and its maximum on each closed subinterval occurs at an endpoint.

\subsection{The Ordinary Case by Hand}\label{sec:hand}
Let $b=1$. When $a\ge32$, convexity and $B(1/32)<B(0)=.296$ give
\[
 r\log W>\kappa\log a-.296>0.
\]
Moreover $\kappa/r>.339$ and $.296/r<1.125$. This proves both assertions for $a\ge32$.

For $2\le a<32$ suppose $W=1$. The odd part of $a+1$ must be powerful. Up to $32$ the only odd powerful numbers are $1,9,25,27$, so the entire list is
\begin{center}
\begin{tabular}{c|rrrrrrrr}
\toprule
$a$&3&7&8&15&17&24&26&31\\
$X$&5&25&65&113&145&577&677&481\\
\bottomrule
\end{tabular}
\end{center}
Every prime of $X$ is $1\bmod4$ because $a^2\equiv-1$ modulo that odd prime. In particular $X<5^5$ has at most four prime factors counted with multiplicity. If none occurs just once, the only possible exponent patterns are $2,3,4$ and $2+2$. All but $3$ give a square, and $3$ gives a cube. Only $25$ qualifies.

For $a=7$ we have $Z=1201$, which is prime. Its possible prime divisors are $1\bmod8$, and $17$ is the only such prime below $\sqrt{1201}$, with $17\nmid1201$. This contradicts \eqref{eq:W}. For these small bases the quantitative bound follows from $W\ge3$. Also $\gcd(a-1,N_8(a))\mid8$. This proves the case $n=8$ of \cref{thm:ordinary}.

\subsection{Coprime Pairs}\label{sec:pairs}
For $0\le t\le.47$, convexity gives $B(t)\le\max(B(0),B(.47))<.520$. For $.47\le t<1$ we have $A(t)\le A(.47)<.520$. Hence
\[
             r\log W>\kappa\log a-.520 .
\]
This proves the quantitative bound of \cref{thm:eight}, since $.520/r=1.976$. It gives $W>1$ for $a\ge340$.

For the remaining pairs, we can restrict the two factors $a+b$ and $X$ before recovering $a$ and $b$. Suppose $a<340$ and $W=1$. Write $s=a+b$ and $z=X$. Then
\begin{equation}\label{eq:pairsets}
\begin{aligned}
 &s<680,\qquad s=2^j u^2 v^3,\qquad u,v\ \text{odd},\\
 &z<2\cdot340^2/g,\qquad z=h^2 k^3,\qquad
                       p\mid hk\ \Longrightarrow\ p\equiv1\pmod4 .
\end{aligned}
\end{equation}
Here all parameters other than $j\ge0$ are positive integers and $p$ is prime. Indeed every exponent at least two is $2i+3j'$ with $j'\in\{0,1\}$, and every prime of $X$ sees $-1$ as a square. For $g=1$ take $s$ odd, and for $g=2$ take it even.

Since $2gz-s^2=2(a^2+b^2)-(a+b)^2=(a-b)^2$, retain only pairs for which $2gz-s^2=d^2$ with $0<d<s$. The numbers $(s+d)/2,(s-d)/2$ must be coprime integers in the indicated range. These steps give exactly
\begin{center}
\begin{tabular}{c|rrr}
\toprule
$g$&\multicolumn{3}{c}{$(a,b)$}\\
\midrule
1&$(40,9)$&$(156,133)$&$(247,96)$\\
2&$(7,1)$&$(137,7)$&$(161,127)$\\
\bottomrule
\end{tabular}
\end{center}
For $(247,96)$ we have $Z\equiv35\cdot41\bmod 41^2$. For the other five pairs, every prime dividing $Z$ is $1\bmod8$ since $a/b$ has order eight modulo that prime. The only possibilities below $73$ are $17,41$, and neither divides any of the five values. Each $Z$ is less than $73^5$, so a powerful $Z$ would be a square or a cube. But in all five cases
\[
               Z\bmod11\in\{2,6,8\},\qquad Z\bmod7\in\{2,4\}.
\]
The first set contains no squares modulo $11$, and the second no cubes modulo $7$. Thus $P(Z)>1$ in every case. This proves \cref{thm:eight}.

\section{Rational Directions at Lengths Six and Seven}\label{sec:short}

What can the six points prove when the exponent left after division is too small? A repeated prime of the base makes the local bound stronger, and a repeated prime of $a-1$ reduces the loss on division. We keep track of these improvements separately.

In this section use $B=a^n$, $y=1$. The arguments of \cref{sec:cover} only require $m\ge4$ at primes of $a$ and the stated condition at primes of $y$ is vacuous. Thus we can use the same estimates for $n=6,7$ and also for $n=3$ when $a$ is powerful.

\begin{theorem}\label{thm:short}
If $a\ge2$ and either $a$ or $a-1$ is powerful, both $N_6(a)$ and $N_7(a)$ have a simple prime factor. More generally, for any $a\ge2$ the following inequalities are necessary for exceptions at the two lengths.
\begin{align}
 P(N_6(a))=1\quad &\Longrightarrow\quad
 P(a-1)>\e^{-2.21}a^{.462}\left(\frac{a}{\rad(a)}\right)^{.684},
 \label{eq:shortsix}\\
 P(N_7(a))=1\quad &\Longrightarrow\quad
 P(a-1)P(a)^{.43225}>\e^{-2.10}a^{1.178} .
 \label{eq:shortseven}
\end{align}
\end{theorem}

In particular a length-seven exception must satisfy $P(a)>\exp(-2.10/.43225)a^{.178/.43225}$, since $P(a-1)<a$. The difficulty occurs when $a$ and $a-1$ are both squarefree. Then the left side of \eqref{eq:shortseven} is $(a-1)a^{.43225}$, of order $a^{1.43225}$. The exponent $1.43225$ exceeds $1.178$ on the right, so the inequality is compatible with arbitrarily large values of $a$. We will need a different comparison to obtain an upper bound on all exceptional bases.

\subsection{Bounds Depending on the Factorization of the Base}

\begin{table}[ht]
\centering
\caption{Additional lower bounds for $H_p$ at primes dividing $a$. A star uses \eqref{eq:ninepair} with $c=m/2$ and $d=c-1$ for even $m$, $d=c-2$ for odd $m$.}\label{tab:short}
\begin{tabular}{ccrrr}
\toprule
$m$&$p$&$w_0$&$w_1$&strict lower bound\\
\midrule
6&$\ge5$ or $2$&1.177&.763&1.1217\\
6&3&.736&.603&1.0259\\
$6^*$&2&.85&.60&1.405\\
7&$\ge5$&1.375&.922&1.3631\\
7&3&.883&.763&1.2717\\
$7^*$&2&.858&.637&1.3905\\
14&$\ge5$ or $2$&2.841&2.039&2.95356\\
14&3&2.218&1.869&2.9121\\
$14^*$&2&2.630&1.869&3.210\\
15&2&2.964&2.001&2.962\\
$21^*$&2&4.02&2.80&4.616\\
$28^*$&2&5.68&4.14&6.280\\
35&2&7.129&5.267&7.4578\\
$35^*$&2&7.129&5.267&7.707\\
\bottomrule
\end{tabular}
\end{table}

For $p\mid a$ write $e=v_p(a)$. We record the following three deductions, with the indicated $\sigma$ giving a bonus at 2. We include $n=3$ because $a^3+1$ is a factor of $N_6(a)$. For this row we assume $a$ powerful.
\begin{equation}\label{eq:shortrows}
\begin{array}{c|c|c}
 n & H_p\text{ lower bound before adding }
         \sigma\one_{p=2}-.097\one_{p=3} & \sigma\\ \hline
 3& .5608e & .063\\
 6&1.1217e+.18(e-1) & .063\\
 7&1.47675e-.11375\one_{e=1}&.027\ (e=1),\quad .16\ (e\ge2)
\end{array}
\end{equation}

For $n=6$ start at $m=6$ and use the isolated increment $6\cdot.2173>1.1217+.18$. At 2 use the paired row for $e=1$. For $e\ge2$ at 2 start at $m=12$ using the additional isolated estimate
\[
                    H_2>2.5075\qquad(w_0=2.426,\ w_1=1.707).
\]
This exceeds $2\cdot1.1217+.18+.063$, and each further increment suffices.

For $n=3$ start at $e=2$ with $m=6$. At odd primes a step of $3\cdot .2173$ suffices. At 2 use the paired rows at $6,9$, then use the isolated row at $6$ for even $e\ge4$ with the stronger derivative estimate for even orders. For odd $e\ge5$ use the isolated row at $15$ with the weaker derivative estimate. In both progressions the required bonus holds at their starting points.

For $n=7$ the rows at $m=7$ apply when $e=1$. At odd primes start at $14$ for $e\ge2$, using $7\cdot.2173>1.47675$. At 2 use the four paired rows for $2\le e\le5$. For even $e\ge6$ the isolated bound at $14$ permits the increment along even orders. For $e\ge7$ the weaker derivative estimate and the isolated row at $35$ suffice regardless of parity. The two initial inequalities are
\[
  2.95356+28\cdot.2173>6\cdot1.47675+.16,\qquad
  7.4578+14\cdot.2173>7\cdot1.47675+.16.
\]
The paired rows are used only at the orders displayed in the tables.

\subsection{Proof of the Restrictions and the Two Families}
Put
\[
 D_n(a,\sigma)=.26460+.097\log3-\sigma\log2+
                  1/(6a^n)+a^{-n/3}.
\]
If $P(N_n(a))=1$, then $P(a^n-1)\le P(a-1)$ since every simple prime of the product must occur simply in the first factor. To sum the terms depending on $e=v_p(a)$, observe that
\[
 \sum_{p\mid a}(e-1)\log p=\log\frac{a}{\rad(a)},\qquad
 \sum_{p\mid a}\one_{e=1}\log p=\log P(a).
\]
The first sum measures repeated factors and the second measures simple factors. For $n=6,7$, sum \eqref{eq:shortrows} and use \cref{lem:off,lem:height}. This gives, respectively,
\begin{align}
 .1217\log a+.18\log(a/\rad(a))
      &<r\log P(a-1)+D_6(a,.063),\label{eq:sixcut}\\
 (1.47675-7/6)\log a
      &<r\log P(a-1)+.11375\log P(a)+D_7(a,\sigma),\label{eq:sevencut}
\end{align}
where $\sigma=.063$ for odd $a$, $.027$ for $2\parallel a$ and $.16$ for $4\mid a$. Bounding $D_n$ by its value at $2$ and using $\sigma\ge.027$ at length seven gives \eqref{eq:shortsix} and \eqref{eq:shortseven}.

\paragraph{When $a-1$ Is Powerful.}
Since $P(a-1)=1$, the first term on the right vanishes in both inequalities. In \eqref{eq:sixcut} we have $a<20$, by substitution at 20 and monotonicity. Hence $a$ belongs to $\{2,5,9,10,17\}$. The values of $a^2+a+1$ are $7,31,91,111,307$. Each has a simple prime, and $\gcd(a^2+a+1,a^3+1)=1$ since the first factor is odd and divides $a^3-1$. This settles length six.

In \eqref{eq:sevencut} use $P(a)\le a$ to give $a<7$. The two possibilities $2,5$ give $N_7=127,19531$, respectively, both with a simple prime factor.

\paragraph{Powerful $a$ at Length Six.}
Here we use $N_6(a)=(a^2+a+1)(a^3+1)$. By the coprimality just proved, if $N_6(a)$ were powerful, each factor would be powerful. Take the plus sign at $n=3$. The first row of \eqref{eq:shortrows} gives
\[
                    .0608\log a<D_3(a,.063).
\]
Substitution at $256$ gives $a<256$. A base $a\equiv1\bmod3$ is impossible since then $3\parallel a^2+a+1$. Also, every prime dividing $a+1$ except possibly 3 must occur at least twice there, because $\gcd(a+1,a^2-a+1)\mid3$. Writing $a=u^2v^3$ with $v$ squarefree, one obtains the complete list below before the $a+1$ condition is imposed.
\[
\begin{array}{c|l}
 v & a<256,\quad a\ge2,\quad a\not\equiv1\bmod 3\\ \hline
 1&9,36,81,144,225\\
 2&8,32,72,128,200\\
 3&27,108,243\\
 5&125\\
 6&216
\end{array}
\]
Only $8$ passes the $a+1$ condition, and $8^2+8+1=73$.

\paragraph{Powerful $a$ at Length Seven.}
Set $\delta=1.47675-7/6-r>.0469$. By \eqref{eq:sevencut} we have
\[
 \delta\log a+r\log\bigl(a/P(a-1)\bigr)<D_7(a,\sigma).
\]
Every powerful $a>1$ is at least four. A square factor in $a-1$ would contribute at least $r\log4$ to the second term, which together with $\delta\log4$ exceeds $D_7(4,.063)$. Thus $a-1$ is squarefree. Substitution at $1200$ for odd $a$, and at $260$ for even $a$, gives $a<1200$ and $a<260$, respectively. We can also omit $a\equiv1\bmod7$, since $7\parallel N_7(a)$ by expansion around $1$.

Writing $a=u^2v^3$ as above leaves thirteen bases. For seven of them the table gives $N_7(a)\equiv cp\bmod p^2$ with $p$ prime and $0<c<p$.
\[
\begin{array}{c|rrrrrrr}
a&4&16&32&108&144&256&675\\ \hline
p&43&29&71&71&211&29&1583\\
c&41&2&55&20&61&19&309
\end{array}
\]
For the remaining set $T=\{27,72,128,196,200,216\}$, each prime of $N_7(a)$ is $1\bmod14$, since $7\nmid N_7(a)$ and $a$ has order seven modulo each prime. The following integer checks suffice.
\[
 \gcd\left(\prod_{a\in T}N_7(a),\prod_{j=1}^{45}(14j+1)\right)=1,\qquad
 N_7(216)<635^5 .
\]
Thus a powerful value would again be a square or a cube. For each $a\in T$ we have
\[
 N_7(a)\bmod11\in\{6,8,10\},\qquad N_7(a)^{52}\bmod157\in\{12,144\}.
\]
The first test excludes squares and the second excludes cubes by Fermat's little theorem. This completes \cref{thm:short}.

\section{Length Seven and the Relative Comparison}\label{sec:relative}

\subsection{Why Four Embeddings Are Useful}
The elementary inequality
\begin{equation}\label{eq:reduce}
                     P(a^7-1)\le P(a-1)W_7(a)
\end{equation}
reduces the problem to finding a large enough coefficient of $\log a$. To see the required size, suppose that $\log P(a^7-1)>(1+\delta)\log a-K_0$ with $\delta>0$. Since $P(a-1)<a$, we would obtain $\log W_7(a)>\delta\log a-K_0$. In \eqref{eq:sevencut} the term involving $P(a)$ prevents us from reaching this conclusion.

We change the construction in \cref{sec:cover} in two ways. First we take thirtieth roots in place of sixth roots. The directions then lie in a real number field of degree four. We use all four embeddings of this field into the real numbers. Second, at each embedding we choose a power of the point that approaches the corresponding image of this direction. We can then use a single direction, called a \emph{flag} in the relative comparison, for all four points.

All four points contribute when $p\mid a$. Only the first uses a second layer, so only that point incurs a loss for a simple prime of $a^7-1$. In this part of the proof $r$ will index the embeddings. The coefficient of $\log P(a^7-1)$ will be denoted by $\mu_*$.

After division by $a-1$ the coefficient left in \eqref{eq:s7master} is only $.07289$. In the leading expression $.07289\log a-1.778$, increasing the constant $1.778$ by one multiplies the threshold for positivity by $\exp(1/.07289)>10^5$. To keep the cutoff small, we will treat the readings jointly at each of $2,3,5$ in \cref{sec:sim}.

\subsection{The Relative Height Inequality}

We use the independent-orders theorem \cite[Theorem 10.2]{Height} together with the relative change of coefficients \cite[Lemma 10.3]{Height}. The former permits a different profile at each embedding. The latter lets us compute the local terms over the field of definition of the directions. We give the resulting inequality in \cref{prop:comparison} and verify stability for our four points in \cref{sec:geometry}.

Let $F$ be totally real of degree $m$, contained in a totally imaginary finite Galois extension $E/\Q$. Keep the local normalizations of \cref{sec:input}. The height of a line represented by $x\in E^2$ is
\[
 h([x])=\frac1{[E:\Q]}\sum_\iota\log\norm{\iota(x)}_\iota
       -\sum_p\sum_{v\mid p}n_v\min_j v(x_j)\log p ,
\]
with conjugation-compatible Hermitian norms of determinant one. At each $v$ choose a flag $\alpha_v\in\PP^1(F)$ and weight $w_v\log p\ge0$ of finite support.

We choose the flag $\alpha_v$ once at $v$. Its images under the embeddings of $F$ supply the local directions for all the points in the comparison.

For each embedding $\sigma:F\to E$ use a constant evaluated line $P_\sigma\in\PP^1(E)$ and an integer step profile $A_\sigma$ of orders $0,1,2$ of compact support in $(0,\infty)$. Set
\[
 \mass(z)=\frac{\ud z}{z^2},\qquad R_\sigma=\int A_\sigma\mass,\qquad
 R_\sigma^{(2)}=\int A_\sigma^2\mass,\qquad
 \Lambda_g=g^{-1}P_{g|_F}\quad(g\in\Gal(E/\Q)).
\]
Here $R_\sigma$ counts layers with their frequency measure. The square in $R_\sigma^{(2)}$ counts a double slot with weight four. The line $\Lambda_g$ expresses the evaluated point in the original coordinates, so that lines from different embeddings can be compared.

Suppose $h(\Lambda_g)=H_\sigma$ when $g|_F=\sigma$. Stability means that no line carries more than half the combined mass of the flags and the lines $\Lambda_g$. Their individual masses are $n_v w_v\log p$ and $R_{g|_F}/[E:\Q]$, respectively.

\paragraph{Local Readings.}
Write $\VV_v$ for the integrated pivot sum in the frame of \cite[\S10.2]{Height}, in units of $\log p$. At a base frequency $1\le u<p$, the slots $(\sigma,s)$ have frequencies $z=p^s u$, $s\in\Z$, and contribute with weight $p^{-s}$ against $\mass(u)$. As in \cref{sec:joint}, a pivot is the infimum of the valuation of a reading on the kernel of the preceding readings. We first read the value and, at a double slot, then read the first-order coefficient. Dropping kernel conditions gives a lower bound. We can therefore work with individual slots, with disjoint pairs or with larger groups. Here a group can contain slots from different embeddings. We give the needed local formulas in \cref{sec:local}.

Let $\CC_p$ be the scalar contact in this frame in units of $\log p$, and put
\[
 D_p=\frac12\sum_\sigma\delta_{p,\sigma}R_\sigma^{(2)},\qquad
 \delta_{p,\sigma}=v(\Dv_{(\iota_v\sigma F)^{\wedge}/\Q_p}).
\]
The scalar contact $\CC_p$ measures interactions between different slots. The correction $D_p$ comes from ramification, through the different ideal $\Dv$. Here $\iota_v$ realizes $v$ and the completion is taken inside $\Cp$. We use this notation when these data are independent of $v\mid p$, as will be the case in our Galois field $F$. The archimedean expression $\arch(A)=C_\infty(A)+D_+(A)$ uses the positive reflection sign. We compute $\CC_p$ in \cref{sec:charges} and use the archimedean kernels of \cref{sec:input} for $\arch$.

\begin{proposition}\label[proposition]{prop:comparison}
If the data above are stable, then
\begin{align}
 &\sum_p\sum_{v\mid p}n_v
    \big(2\VV_v-2m w_v h(\alpha_v)\big)\log p \notag\\
 &\hspace{12mm}\le
 \sum_\sigma\big(2R_\sigma H_\sigma+\arch(A_\sigma)\big)
       +\sum_p(\CC_p+D_p)\log p .
 \label{eq:relative}
\end{align}
\end{proposition}

For the application, read the left side as the sum of the local bounds after paying for the chosen directions. On the right, the heights $H_\sigma$ will contribute a multiple of $\log a$. The remaining terms depend only on the field and the profiles. We compute them in \cref{sec:charges}.

\begin{proof}
Apply \cite[Theorem 10.2]{Height} with $a_g=b_g=A_{g|_F}$ and line $\Lambda_g$ at $g$. Every complex conjugation fixes the image of $F$, so the envelopes are admissible and the clipping correction is zero.

At each automorphism put all its marked intervals in one class, using a different class for each automorphism. This is allowed by the single-automorphism clause of the class definition in \cite[\S9]{Height}. At a fixed automorphism all marks agree, giving $C_\infty(A_{g|_F})$. Each conjugate edge joins equal profiles in different classes and gives the positive reflected interaction. Counting each edge once gives the term $D_+(A_\sigma)$ with the same multiplicity $[E:F]$ as the term $C_\infty(A_\sigma)$. This is the counting in the proof of \cite[Theorem 10.9]{Height} with singleton embedding orbits. We use \cite[Theorem 10.2]{Height} directly to allow different profiles at different embeddings.

The flag lines are defined over $F$, and $g\Lambda_g=P_{g|_F}$ and $a_g=A_{g|_F}$ depend only on the restriction of $g$ to $F$. Thus \cite[Lemma 10.3]{Height} identifies the gain over $E$ with the gain over $F$. In units of $\log p$ the latter is
\[
                \frac1m\left(\VV_v-\frac12\CC_p-\frac12D_p\right).
\]
There are $[E:F]$ extensions of each $\sigma$, so averaging over $g$ gives each embedding weight $1/m$. Multiply the original inequality by $2m$ and move the contact and different terms to the right. This gives \eqref{eq:relative}.
\end{proof}

\section{Four Powers of an Algebraic Unit}\label{sec:geometry}
We now construct the points needed in \cref{prop:comparison}. The main requirement is local. Whenever $p\mid a$, one flag must approximate all four points in their respective embeddings. We first arrange this algebraically, then check the heights and stability.

For the spectral estimates let $a\ge512$. Put $B=a^7$, $C=B-1$ and choose a root $U$ with
\begin{equation}\label{eq:U}
 U^{15}=\frac{\sqrt C+\sqrt B}{i},\qquad
 U^{30}=\frac{1+t}{1-t},\qquad t=\sqrt B/\sqrt C .
\end{equation}
The positive square roots are used at the distinguished embedding. The product of $\sqrt C+\sqrt B$ and $\sqrt C-\sqrt B$ is $-1$, so $U$ is a unit at every finite place. All its conjugates have modulus $\lambda$ or $\lambda^{-1}$, where $\lambda=(\sqrt C+\sqrt B)^{1/15}>1$.

Fix $\zeta=\exp(2\pi i/30)$ and take
\[
 F=\Q(\zeta+\zeta^{-1}),\qquad \J=\{1,7,11,13\}.
\]
The field $F$ is the real subfield of $\Q(\zeta_{15})$, of degree four. Indeed $\Q(\zeta_{30})=\Q(\zeta_{15})$ and complex conjugation identifies the two exponents $r$ and $-r$. The set $\J$ gives one representative from each pair of units modulo $30$. Its embeddings are $\sigma_r(\zeta+\zeta^{-1})=\zeta^r+\zeta^{-r}$ for $r\in\J$. Take $E$ to be a finite Galois extension containing all the data. Set
\[
 X_\eta(V)=(1-V,\eta-\eta^{-1}V),\qquad
 P_r=[X_{\zeta^r}(U^r)],\qquad
 Q_\omega=[X_\zeta(\omega)]\quad(\omega^{30}=1).
\]
The determinant $\zeta-\zeta^{-1}$ is a unit since $\zeta^2$ has order $15$ and $\Phi_{15}(1)=1$. In particular these rows are primitive at every finite place. Complex conjugation fixes $Q_\omega$, and
\begin{equation}\label{eq:flag}
  Q_\omega\in\PP^1(F),\qquad
  \sigma_r Q_\omega=[X_{\zeta^r}(\omega^r)] .
\end{equation}
The two extensions of $\sigma_r$ give the same projective line. The choice of the exponent $r$ in $U^r$ now has a simple explanation. The difference $U^r-\omega^r$ is divisible by $U-\omega$ in the local valuation ring. Hence closeness to $\omega$ gives at least the same precision at every embedding. This is how one flag serves all four points.

\subsection{Heights and Intervals}
At an embedding $\iota$ with $\iota(\zeta)=\exp(i\theta)$ use the Gram matrix
\[
        \frac1{|\sin\theta|}
         \begin{pmatrix}1&-\cos\theta\\-\cos\theta&1\end{pmatrix}.
\]
The squared norm of $X_{\exp(\pm i\theta)}(V)$ is $2|\sin\theta|(1+|V|^2)$. The mean of $\log(2|\sin\theta|)$ is zero by the unit determinant. If $g|_F=\sigma_r$, then $g^{-1}\zeta^r=\zeta^{\pm1}$. By the product formula for $U$,
\begin{align}
 h(Q_\omega)&=\tfrac12\log2,\qquad
 2H_r=2h(g^{-1}P_r)=\log(\lambda^r+\lambda^{-r})\notag\\
 &\hspace{29mm}\le h_r\log a+\tfrac r{15}\log2+a^{-7r/15},
 \qquad h_r=\frac{7r}{30}.
 \label{eq:s7height}
\end{align}
Indeed $1+|V|^2=|V|(\lambda^r+\lambda^{-r})$ for every relevant $V$. To see the upper bound, write $\log(\lambda^r+\lambda^{-r})=r\log\lambda+\log(1+\lambda^{-2r})$. Bound the first term using $\sqrt C+\sqrt B\le2a^{7/2}$ and the second using $\lambda^{-2r}\le a^{-7r/15}$.

Also $P_r$ is nonreal, since conjugation replaces $U^r$ by $1/\overline{U}^r$ in this projective coordinate, and $|U|\ne1$.

Let $b=4/3$ and choose
\begin{equation}\label{eq:profiles}
 A_r(z)=\one_{[h_r,7-h_r)}(z)
                +\one_{r=1}\one_{[b,7-b)}(z),\qquad r\in\J.
\end{equation}
We write $R_r=\int A_r\mass$ and
\[
          \mu_*=\int_b^{7-b}\mass=\frac{39}{68},
       \qquad H=\sum_{r\in\J}h_rR_r=\frac{21124763}{8617640}<2.45134 .
\]
Here $H$ is the coefficient of $\log a$ from the heights in \eqref{eq:relative}. To compute the sum, each interval $[l,u)$ contributes $1/l-1/u$ to $R_r$, with overlapping intervals counted separately. The number $\mu_*$ is the measure of the double layer. For each $p\parallel C$ with $p\ge7$, the isolated estimate will give the term $-\mu_*\log p$.

To see the choice of intervals in \cref{fig:bands}, take contact $7/2$ and weight one. The single layer gives $2I_1(z)=\min(z,7-z)$, while the leading height term costs $h_r$. The layer gives a positive difference exactly between $h_r$ and $7-h_r$. At the first embedding a second layer costs a further $h_1$ in height and $9/8$ for the desired exponent of $P(C)$. Here $9/8=1+1/8$ accounts for division by $a-1$ and the exponent sought for $W_7(a)$. The incremental local reading from \cref{lem:slot} at contact $7/2$ and derivative bound $5/2$ is
\[
 2I_2(z;7/2,5/2)-2I_1(z;7/2)=
 \begin{cases}
   \min(z,7-z),& |z-7/2|\ge1,\\
   3/2+|z-7/2|,& |z-7/2|\le1.
 \end{cases}
\]
This suggests the inner endpoints $h_1+9/8=163/120$ and $7-163/120$ from the leading term alone. We use the slightly wider interval in \eqref{eq:profiles} to accommodate the finite-place contributions. Endpoints do not affect the integrals.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.74cm,y=.52cm,font=\small]
 \foreach \j/\r in {3/1,2/7,1/11,0/13}{
   \node[left] at (-.12,\j+.37) {$r=\r$};
   \fill[tealblue!16] ({7*\r/30},\j) rectangle ({7-7*\r/30},\j+.7);
   \draw[tealblue,line width=.8pt] ({7*\r/30},\j) rectangle ({7-7*\r/30},\j+.7);
 }
 \fill[copper!27] ({4/3},3) rectangle ({7-4/3},3.7);
 \draw[copper,line width=.8pt] ({4/3},3) rectangle ({7-4/3},3.7);
 \node[brick] at (3.5,4.14) {two layers};
 \draw[ink!60,dashed] (3.5,-.3)--(3.5,3.75);
 \draw[ink!65,->] (0,-.35)--(7.27,-.35) node[right] {$z$};
 \foreach \i/\j in {0/0,1.33333/b,3.5/{7/2},5.66667/{7-b},7/7}
    \draw[ink!60] (\i,-.35)--(\i,-.5) node[below] {$\j$};
\end{tikzpicture}
\caption{The four frequency profiles. At $p=7,11,13$, division of the entire $r=p$ interval by $p$ places it in the left single layer of the first interval.}
\label{fig:bands}
\end{figure}

\subsection{The Common Flag and Stability}
We need both a good approximation at each prime and a bound on how often a single flag can be chosen. We treat these requirements in turn. At $p\mid a$ set $e=v_p(a)$ and
\begin{equation}\label{eq:wc}
 c_p=\tfrac72 e-\one_{p\in\{3,5\}},\qquad
 \begin{array}{c|ccc}
   w_v & e=1 & e=2 & e\ge3\\ \hline
   p=2& .675&1.68&e-.32\\
   p=3& .57&1.58&e-.39\\
   p=5& .64&1.67&e-.33\\
   p\ge7&1&2&e
 \end{array}
\end{equation}

Choose the flag $Q_\omega$ with $v(U-\omega)=c_p$. For odd $p$ we have $v(U^{30}-1)=7e/2$ by \eqref{eq:U}. At $2$ the valuation is $7e/2+1$. Hensel's lemma at $1$ gives a thirtieth root of $U^{30}$ of distance valuation $v(U^{30}-1)-v_p(30)$ from $1$, since $v(U^{30}-1)>2v_p(30)$. If $V$ is this root, then $\omega=U/V$ satisfies $\omega^{30}=1$ and $v(U-\omega)=v(V-1)$. The extra unit of valuation at $2$ cancels $v_2(30)$, which explains why the subtraction in $c_p$ occurs only at $3$ and $5$. It is unique since differences of distinct thirtieth roots have valuation at most one. At $p\nmid a$ the weight is zero.

The weights satisfy $w_v\le2c_p/7$. The total flag mass is at least $\log a-.43\log30$, since $w_v=e$ for $p\ge7$ and $0\le e-w_v\le.43$ at the other three primes. For each fixed $\omega$, sum over the places assigned to $Q_\omega$. By the height bound for the determinant of two rows,
\[
 \frac72\sum_p\sum_{\substack{v\mid p\\\alpha_v=Q_\omega}}n_v w_v\log p
 \le h(P_1)+h(Q_\omega).
\]
Indeed, the determinant of the two primitive rows is a unit times $U-\omega$. Its local valuations are nonnegative, and the absolute value of its image at infinity is bounded by the product of the two norms. By \eqref{eq:s7height} the right side is less than $\tfrac74(\log a-.43\log30)$ for $a\ge512$. Thus no flag holds half the flag mass.

For the remaining lines, as $g$ varies over extensions of $\sigma_r$, the lines $g^{-1}P_r$ are equidistributed over an orbit of size at least two since $P_r\notin\PP^1(\sigma_r F)$. None is a flag. This proves stability.

\section{Local Estimates for the Four Points}\label{sec:local}
The local calculation has three parts. We first recover the two functions from \cref{sec:input} over the field $F$. We then find their parameters according as $p$ divides $a$ or not. Finally, at $7,11,13$ we gain an extra term by pairing the first embedding with one other embedding.

Use a local flag basis over $\OO_F\otimes\Z_p$. At the slot for $\sigma_r$ the basis is evaluated by $\sigma_r$. For a primitive marked row with coefficients proportional to $(1,s)$ in that basis, write $v(s)\ge c\ge0$. At weight zero we may use either coordinate as unit denominator for the isolated calculation. We display the parameters of the functions in \eqref{eq:isolated} explicitly. With $x=w_v z$ they are
\[
 I_0(x)=0,\quad I_1(x;c)=\min(x/2,c-x/2),\quad
 I_2(x;c,d)=\min(x,d,2c-x).
\]

\subsection{A Double Slot over the Coefficient Field}
We use $\Ainf$, $\xi$, and the absolute first-order coefficient $\partial$ from \cref{sec:input}, with the tame bounds \eqref{eq:tame}. The value of a lift is unchanged when we pass to the relative evaluation. Its first-order coefficient depends on the generator used for the kernel. If $\xi=\xi_\sigma T$, a term $\xi D$ becomes $\xi_\sigma(TD)$. Thus we must include the valuation of the evaluated multiplier $T$.

\begin{lemma}\label[lemma]{lem:slot}
A single slot contributes at least $I_1(x;c)$. If the first-order coefficient in the relative parameter has valuation at least $d$ with $d\le c$, the sum of the two pivots at a double slot is at least $I_2(x;c,d)$. Both estimates are before the frequency discount $p^{-j}$ at $z=p^j u$.
\end{lemma}
\begin{proof}
After Frobenius transport to shift zero work in the corresponding component of $A_{\rm inf}\otimes_\Z\OO_F$. Write $\xi_\sigma$ for the generator of the evaluation kernel there, as in \cite[\S10.2]{Height}. The absolute generator $\xi$ belongs to this kernel. The natural map from the absolute thickening to the relative one after inverting $p$ preserves the algebraic lifts by uniqueness. Hence the coefficient of $\xi_\sigma$ relative to the same bracket is the absolute coefficient times the evaluation of $\xi/\xi_\sigma$. The valuation of this multiplier equals the different valuation by the generator comparison in the proof of \cite[Lemma 10.3]{Height}. It is $1-1/(p-1)$ at $3,5$ and zero elsewhere for our $F$.

For rational $x$ remove the common shift of valuation $-x/2$ from the two input coordinates. The resulting output is
$\br{r_0}Y_1+\wt sY_2$ with $v(r_0)=x$ and integral $Y_i$. The value pivot is $\min(x,v(s))$ before restoring the shift. If $x\le v(s)$ its kernel is
\[
 Y_1=-\br{s/r_0}Y_2+\xi_\sigma Z.
\]
The next coefficient has valuation at least $\min(x,d)$. Adding the first pivot $x$ and restoring the shift $-x/2$ twice leaves $\min(x,d)$.

If $x>v(s)$, solve instead for $Y_2=-\br{r_0/s}Y_1+\xi_\sigma Z$. The next valuation is at least $\min(v(s),d+x-v(s))$. The sum after restoring the shifts is bounded below by
\[
 v(s)+\min(v(s),d+x-v(s))-x=\min(2v(s)-x,d).
\]
Both cases give at least $\min(x,d,2c-x)$. Using just the first pivot gives $\min(x,v(s))-x/2\ge I_1(x;c)$. This is the two-layer calculation of \cite[Lemma 2.4]{Height} in the relative frame. Only rational shifts are needed before integration, with the bounds extending by continuity.
\end{proof}

\subsection{At Primes Dividing the Base}
\begin{lemma}\label[lemma]{lem:s7on}
Let $p\mid a$. All four embeddings admit the contact bound $c=c_p$ in \eqref{eq:wc}. In the first embedding we may take $d=c-1-\one_{p=2}+\one_{p\in\{3,5\}}(1-1/(p-1))$.
\end{lemma}
\begin{proof}
By \eqref{eq:flag} the primitive determinant at $\sigma_r$ has valuation $v(U^r-\omega^r)\ge c$. The coefficient of the first basis row is a unit, so this is the valuation of the local parameter. For odd $p$ the Hensel lift in \cref{sec:geometry} belongs to the tame field generated by $t$, and adjoining the thirtieth roots of unity is tame at odd primes. Apply \eqref{eq:tame} and the change of generator in \cref{lem:slot}. At $2,3,5$ each $r$ is prime to $p$. Dividing $U^r-\omega^r$ by $U-\omega$ gives a sum congruent to $r\omega^{r-1}$ in the residue field. This is a unit, so all four contacts are exactly $c$.

At $2$ we have $v(\partial\log t)\ge-2$ by squaring $t$, since $t^2\in\Q_2$. Thus $\partial t$ is integral. The identity $U^{30}-1=2t/(1-t)$ gives $v(\partial\log(U^{30}-1))\ge-2$. To isolate the factor $U-\omega$, we first check that $\partial U$ is integral. In the equation for $U^{15}$, the term $\sqrt C/i$ belongs to $\Q_2$ because $1-B\equiv1\bmod8$. The derivative of $\sqrt B/i$ has valuation at least $7e/2-2$ by squaring. Consequently $\partial U$ is integral.

The thirtieth roots of unity are unramified at 2. Each $U-\omega'$ with $\omega'\ne\omega$ has valuation at most one and integral derivative. Removing these factors from $U^{30}-1$ gives $v(\partial\log(U-\omega))\ge-2$. The remaining factors in the parameter are a constant unit from the unramified field and the inverse of a linear expression in $U$ with unit value. Their logarithmic coefficients are integral.
\end{proof}

\subsection{At Other Primes}
\begin{lemma}\label[lemma]{lem:s7off}
For $p\nmid a$ put $\chi_p=\one_{p\parallel C}$. With weight zero the single layers have isolated contribution zero. For the double slot one may take
\[
 (c,d)=
 \begin{cases}
 (1/2,-1-\chi_p/2),&p=2,\\
 (0,-1/(p-1)-\chi_p/2),&p=3,5,\\
 (0,-\chi_p/2),&p\ge7.
 \end{cases}
\]
At $2$ one can take the same flag $Q_\omega$ for all four embeddings, with every contact exactly $1/2$.
\end{lemma}
\begin{proof}
Use $U^{15}=\sqrt C/i+\sqrt B/i$. At odd $p$ the second term is unramified. The first has derivative of valuation at least $-\chi_p/2$ by \eqref{eq:tame}, since a unit square root is unramified and an order of at least two gives an integral derivative. Division by $15U^{14}$ loses one unit of valuation at $3,5$ only. The coefficients in the projective coordinate and in the local basis are tame at $3,5$ and unramified elsewhere. Passing to a coordinate with unit denominator preserves the absolute bounds. At $3,5$ the change of generator in \cref{lem:slot} leaves the net bound
\[
       -\chi_p/2-1+\big(1-1/(p-1)\big)=-\chi_p/2-1/(p-1).
\]

Suppose $p=2$. Now $v(U^{30}-1)=1$. The reduction of $U$ is a fifteenth root of unity. Let $\omega$ be its unique lift among the fifteenth roots. Only $\omega,-\omega$ in the thirtieth roots have that reduction. As $v(2\omega)=1$ and the two distances have valuations summing to one, both valuations are $1/2$. All four exponents are odd, giving the same contact after taking powers.

By squaring, $v(\partial(\sqrt C/i))\ge v(C)/2-2$ and $v(\partial(\sqrt B/i))\ge-1$. Division by $15U^{14}$ costs nothing. For $\chi_p=0$ we have $v(C)\ge2$, so both terms have derivative of valuation at least $-1$. For $\chi_p=1$ the common bound is $-3/2$. The integral errors in the sum and the fifteenth power preserve these bounds. The final coordinate is a fractional linear function of $U$ with unramified integral coefficients and unit denominator, so the same estimate holds there.
\end{proof}

\subsection{A Pair at Each of Three Primes}

For example, when $p=7$ the interval for $r=7$ is $[49/30,161/30)$. Dividing by seven gives $[7/30,23/30)$, contained in the single layer of $A_1$. We can pair each upper slot with a lower slot whose frequency is seven times smaller. The two readings are related by the seventh power map modulo $7$.
\begin{lemma}\label[lemma]{lem:pair}
At $p=7,11,13$ the integrated pivot sum $\VV_v$ exceeds or equals the sum of the isolated lower bounds above plus $R_p$. In this formula the subscript on $R_p$ is the embedding index $r=p$.
\end{lemma}
\begin{proof}
For $z\in[h_p,7-h_p)$ we have $1\le z<p$. Take $z$ as the base frequency in \cref{sec:relative}. The shifts $-1$ and $0$ give $u=z/p$ and $z$, respectively. Then $h_1\le u<b$, so both $(1,u)$ and $(p,z)$ are single slots. They lie on the same component, since $\sigma_p$ acts on $F$ by arithmetic Frobenius at $p$. As $F$ is unramified here we may identify this component with $A_{\rm inf}$ and transport the lower shift to zero, as in \cite[Example 10.4]{Height}. All these pairs are disjoint.

First take $p\nmid a$. The coordinates of $X_{\zeta^p}(U^p)$ agree modulo $p$ with the $p$th powers of those of $X_\zeta(U)$. This uses the binomial theorem in the valuation ring, hence congruence modulo $p$ even if the ambient field is ramified. The evaluated flag bases have the same compatibility. On the lower kernel the upper reading therefore vanishes modulo $p$ by $\theta\varphi(Y)\equiv(\theta Y)^p\bmod p$. This adds at least one to the isolated upper value zero.

Now let $p\mid a$. Write $s,s'$ for the parameters at the lower and upper slots. We have $v(s)=c=7v_p(a)/2$ and $v(s')\ge c+1$ by expanding $U^p-\omega^p$. Indeed, write $U=\omega+h$ with $v(h)=c$. All intermediate binomial coefficients are divisible by $p$ and $v(h^p)=pc\ge c+1$. Put $x=w_v u$. Since $u<1$, we have $x<c$. With the common shift removed, the lower kernel from \cref{lem:slot} gives the upper reading
\[
     (s'-s^p)\theta\varphi(Y_2)+r_0^p\theta\varphi(\xi)\theta\varphi(Z).
\]
Its valuation is at least $\min(c+1,px+1)$, using $pc\ge c+1$ and $v(\theta\varphi(\xi))=1$. Before restoring the common shift the upper isolated bound was $\min(c,px)$. Again the gain is at least one. Integrating the discounted gain gives $R_p$ since $\mass(pu)=p^{-1}\mass(u)$.
\end{proof}

\section{The Constants for the Relative Comparison}\label{sec:charges}

After the height terms in \eqref{eq:s7height} have been separated, the right side of \eqref{eq:relative} still contains terms at infinity and at finite primes. We evaluate these in turn. At $7,11,13$ we also deduct the gain from \cref{lem:pair}. This leaves $2,3,5$ as the only primes with a positive net cost.

\paragraph{Archimedean Terms.}
For each $A_r$ apply the reciprocal-interval formulas of \cref{sec:input} for $\arch(A_r)=C_\infty(A_r)+D_+(A_r)$. Using $\Gamma>2.41509272$ gives
\begin{equation}\label{eq:arch}
        \sum_{r\in\J}\left(\arch(A_r)+\frac r{15}R_r\log2\right)<-4.95652 .
\end{equation}
Since $R_1<4.72$, $\sum_rR_r<6$ and $a^{7/15}>18$ for $a\ge512$, the remainders in \eqref{eq:s7height} sum with weights $R_r$ to less than $5a^{-7/15}$.

\paragraph{Contacts and Differents.}
For $q\ge1$ write
\[
 J_{ij}(q)=\int A_i(z)A_j(z/q)\mass(z).
\]
Thus $J_{ij}(q)$ measures how much of the $i$th profile overlaps the $j$th profile after its frequencies are multiplied by $q$. In the coordinate $1/z$ the measure becomes ordinary length, with reversed endpoints. An interval $[l,u)$ of order $k$ in $A_i$ and $[x,y)$ of order $k'$ in $A_j$ contribute
\[
     kk'\max\{0,\min(1/l,1/(qx))-\max(1/u,1/(qy))\}.
\]
Put $L_p=15/\gcd(15,p)$, write $i\sim_p j$ for $i\equiv\pm j\bmod L_p$, and let
\[
        e_p=\begin{cases}p-1,&p=3,5,\\1,&p\ne3,5.\end{cases}
\]
The field $F$ is tamely ramified with these indices. Indeed at $3,5$ the inertia subgroup in $\Q(\zeta_{15})$ fixes the prime-to-$p$ roots, and its image in the real quotient has the same size since complex conjugation does not fix these roots.

On the unramified part the Frobenius action raises roots to the $p$th power. Thus for shifts differing by $k\ge0$, the higher index $i$ and lower index $j$ use the same component precisely when $i\sim_p p^k j$. At equal shifts two distinct embeddings on this component have uniformizer difference of valuation $1/e_p$ by tameness. The different has valuation $1-1/e_p$.

The scalar contact formula of \cite[\S6.2 and \S10.2]{Height} therefore gives
\begin{align}
 \CC_p+D_p
 &=\frac1{2e_p}\left((e_p-1)\sum_{i\in\J}J_{ii}(1)
               +\sum_{\substack{i,j\in\J\\i\ne j,\ i\sim_p j}}J_{ij}(1)\right)\notag\\
 &\quad+\frac1{e_p}\sum_{\substack{k\ge1\\p^k<29}}
        \ \sum_{\substack{i,j\in\J\\i\sim_p p^k j}}J_{ij}(p^k).
 \label{eq:contact}
\end{align}
At distinct shifts the contact is $p^{-s}/e_p$ for the higher shift $s$, and $p^{-s}\mass(u)=\mass(p^s u)$. The factor $1/2$ in the equal-shift pair sum counts unordered pairs. The smallest frequency is $h_1=7/30$ and the largest endpoint is $7-h_1=203/30$. Their ratio is $29$, so $p^k\ge29$ gives no overlap of positive measure.

Define $B_p=R_p$ for $p\in\{7,11,13\}$ and $B_p=0$ otherwise. When $p\ge7$, the only positive overlaps in \eqref{eq:contact} have $k=1$, $j=1$, $i=p$ for $p=7,11,13$. In fact $j\ge7$ gives $p h_j>7$, and for $17\le p<29$ the corresponding index $i=30-p$ gives $p h_1=7-h_i$. Hence $\CC_p+D_p=B_p$ for $p\ge7$.
The gain $B_p$ in \cref{lem:pair} occurs in $\VV_v$, whose coefficient in \eqref{eq:relative} is two. Moving this gain to the right gives the net term $T_p=(\CC_p+D_p-2B_p)\log p$. We obtain
\begingroup\setlength{\arraycolsep}{3pt}
\begin{equation}\label{eq:costs}
\begin{array}{c|rrrrrr}
 p&2&3&5&7&11&13\\ \hline
 T_p
     &<.81548 &<2.80801 &<5.39950 &<-.82878 &<-.39336 &<-.19896
\end{array}
\end{equation}
\endgroup
and the expression vanishes elsewhere.

\section{Simultaneous Elimination in Two Coordinates}\label{sec:sim}

The contact terms at $2,3,5$ in \eqref{eq:costs} are large enough to affect the final cutoff. To recover some of this cost, we must use the fact that several slots impose conditions on the same two input coordinates.

Consider two single slots $i$ and $j$. If we choose the first coordinate as the pivot at $i$ using the rule below, the coefficient of that coordinate at $j$ acquires a factor from the kernel at $i$. This increases its valuation by the contact $\kappa_{ij}$. We obtain this extra term if we use the first coordinate again at $j$. If we use the other coordinate, we can still keep its original lower bound. A double slot adds one complication. Assigning its two readings to different coordinates can cost a first-order term. We now make these rules precise.

\subsection{The Two-Column Bound}

Fix a prime in $\{2,3,5\}$, a base frequency $1\le u<p$ and one component of the relative frame. Index its distinct slots by $i$. At shift $s_i$ write
\[
 q_i=p^{-s_i},\qquad \nu_i(H)=q_i v(\theta_i H),\qquad
 \kappa_{ij}=\frac{\min(q_i,q_j)}{p-1}\quad(i\ne j).
\]
The factor $q_i$ accounts for the change of frequency from $u$ to $p^{s_i}u$. We include it also when $\nu_i$ is applied to evaluated coefficients. Let $\xi_i$ generate the kernel of $\theta_i$. We need only $\nu_i(\xi_j)=\kappa_{ij}$ from \cref{sec:charges}, the surjectivity of each integral evaluation, and the fact that a bracket has the same discounted valuation everywhere on a component. These are the relative-frame properties of \cite[\S6.2 and \S10.2]{Height}.

A row $(A_i,B_i)$ is read to order $k_i\in\{1,2\}$ at slot $i$. Work modulo $\xi_i^{k_i}$ after inverting $p$ where necessary. Write $a_i,b_i$ for its evaluated coefficients and use finite bounds
\begin{equation}\label{eq:coeffs}
                 \nu_i(a_i)\ge\alpha_i,\qquad \nu_i(b_i)\ge\beta_i .
\end{equation}
Each evaluated row is nonzero. For a nonintegral value the bracket is taken in the localization at nonzero brackets, which maps to each thickening since the evaluated denominators are nonzero. At a double slot we need the first-order term that remains after the value has been made zero. The combination $[a_i]B_i-[b_i]A_i$ vanishes on evaluation, since $a_ib_i-b_ia_i=0$. We can therefore divide by $\xi_i$ and define
\[
 \Omega_i=\theta_i\left(\frac{[a_i] B_i-[b_i] A_i}{\xi_i}\right),
\]
where brackets here denote multiplicative lifts at the indicated slot, with $[0]=0$. We assume
\begin{equation}\label{eq:wedge}
 \nu_i(\Omega_i)\ge\alpha_i+\beta_i-\lambda_i,\qquad
                 \lambda_i\ge0,\qquad \lambda_i\ge\kappa_{ij}\quad(j\ne i).
\end{equation}
Changing either bracket preserves the bound. Indeed two such lifts of a nonzero value have difference divisible by $\xi_i$ after factoring out a bracket of their common valuation. The evaluated quotient before this factorization has at least that valuation. The same argument applies to a sum of integral brackets vanishing on evaluation, using the least valuation of its terms. Set $\lambda_i=0$ at a single slot.

In the following minimum, $x_i$ counts the readings assigned to the first coordinate and $y_i$ those assigned to the second. For a double slot the possibilities are $(2,0),(1,1),(0,2)$. Only the middle choice incurs the loss $\lambda_i$. Between two distinct slots, $x_i x_j+y_i y_j$ counts the pairs assigned to the same coordinate.

\begin{proposition}\label[proposition]{prop:columns}
Under \eqref{eq:coeffs} and \eqref{eq:wedge} the sum of the discounted pivots is at least
\begin{equation}\label{eq:two}
 \min_{\substack{x_i+y_i=k_i\\ x_i,y_i\in\Z_{\ge0}}}
 \left\{\sum_i(\alpha_i x_i+\beta_i y_i-\lambda_i x_i y_i)
       +\sum_{i<j}\kappa_{ij}(x_i x_j+y_i y_j)\right\}.
\end{equation}
\end{proposition}

\begin{proof}
We induct on the total number of readings. We will choose the first pivot, check that the remaining rows satisfy the same hypotheses, and then identify the change in the expression being minimized. The empty case is immediate. The pivot sum is independent of the order of requests that respects the order within each slot, by the pivot rule in \cite[\S2.2 and \S10.2]{Height}.

\emph{Choosing the first pivot.}
Choose a slot $l$ maximizing the absolute difference of the two \emph{actual} discounted valuations. A zero coefficient has valuation $+\infty$. Interchanging the two columns globally if needed, take $a_l\ne0$ with
\[
 R=\nu_l(b_l)-\nu_l(a_l)\ge0,\qquad
 R\ge\nu_j(b_j)-\nu_j(a_j)\quad(j\ne l).
\]
Read the value at $l$. It gives the pivot $t=\nu_l(a_l)$, and its kernel on the two input coordinates has the parametrization
\begin{equation}\label{eq:kernel}
          Y_1=\xi_l Z_1-\rho Z_2,\qquad Y_2=Z_2,\qquad
          \rho=[b_l]/[a_l] .
\end{equation}
Here $\rho$ is an integral bracket, possibly zero. The two new coordinates are free because the evaluation kernel is generated by $\xi_l$.

\emph{The other slots.}
After substituting \eqref{eq:kernel}, the row at $j\ne l$ becomes $(A_j\xi_l,B_j-\rho A_j)$. The change of coordinates has determinant $\xi_l$, with $\nu_j(\xi_l)=\kappa_{jl}<\infty$. Its evaluation at $j$ is therefore invertible over the local field, so the new evaluated row is still nonzero. Its new bounds are
\[
              \alpha'_j=\alpha_j+\kappa_{jl},\qquad
              \beta'_j=\beta_j .
\]
The determinant valuation gives the first increase. For the second entry, if $\rho\ne0$, the discounted valuation of the bracket $\rho$ is $R$ at every slot. Hence
\[
        \nu_j(\rho A_j)=R+\nu_j(a_j)\ge\nu_j(b_j).
\]
Subtracting $\rho A_j$ from $B_j$ preserves the required lower bound, even if the two leading terms cancel. When $\rho=0$ the second entry is unchanged.

We next verify \eqref{eq:wedge} for every other double slot. Its right side increases by $\kappa_{jl}$ because the first coefficient bound has increased by that amount. We must therefore check the first-order term as well. Suppress $j$ and write $\kappa=\kappa_{jl}$, $K=[\theta_j(\xi_l)]$, so $\xi_l=K+\xi_j T$ with $T$ integral. Choose the new lift of the first coefficient to be $[a]K$. The new lift of the second can be written
\[
                   [b']=[b]-\rho[a]+\xi_j H,\qquad \nu_j(H)\ge\beta .
\]
If all three terms vanish, take $H=0$. Otherwise factor out a bracket of the least discounted valuation among the nonzero terms. This valuation is at least $\beta$, even when $\beta$ is negative. The remaining terms are integral and their sum with signs evaluates to zero, so it is divisible by $\xi_j$. This gives the bound on $H$ even when $b'=0$. Substitution gives
\[
   \Omega'=\theta_j(K)\Omega-
         \theta_j\big( ([b]-\rho[a]) A T+H A\xi_l\big).
\]
The three terms have valuations at least $\kappa+\alpha+\beta-\lambda_j$, $\alpha+\beta$, and $\alpha+\beta+\kappa$, respectively. Since $\kappa\le\lambda_j$, even the middle term has valuation at least $\alpha+\kappa+\beta-\lambda_j$. This is precisely $\alpha'_j+\beta'_j-\lambda_j$. Thus we may keep the original bound $\beta_j$ throughout, even if the second entry has risen in valuation.

\emph{The chosen slot.}
If $l$ was single it disappears. If double, the remaining reading at $l$ is now a single row. Dividing by $\xi_l$ in \eqref{eq:kernel} and evaluating gives the row
\[
                  (a_l,\Omega_l/a_l).
\]
Indeed, the coefficient of $Z_1$ before division is $A_l\xi_l$. The coefficient of $Z_2$ is $B_l-\rho A_l$, which gives $\Omega_l/a_l$ by definition. Use the bounds $t$ and $\alpha_l+\beta_l-\lambda_l-t$ for this row. The first pivot and a second assignment to the first coordinate cost $2t\ge2\alpha_l$. The first pivot and an assignment to the second coordinate cost at least $\alpha_l+\beta_l-\lambda_l$. For a single slot we have simply $t\ge\alpha_l$.

Apply the induction hypothesis to the remaining readings. Extend each assignment by putting the first reading at $l$ in the first coordinate. Each increase $\kappa_{jl}$ in $\alpha_j$ pays precisely for pairs with the first reading at $l$ assigned to the first coordinate. Thus each assignment for the reduced problem, together with the first pivot, costs at least the expression in \eqref{eq:two} for its extension. Allowing the first reading to use either coordinate can only lower that minimum. This proves the claim.
\end{proof}

\subsection{Application to the Four Profiles}

Let $w=w_v$ and $X=wu$. In the notation of \cref{lem:s7on,lem:s7off} use
\begin{equation}\label{eq:inputjoint}
 \alpha_i=X/2,\qquad \beta_i=q_i c-X/2,\qquad
             \lambda_i=q_i(c-d)\quad\text{at a double slot}.
\end{equation}
The first two formulas apply at every slot. For positive contact the row up to a local unit is $(\br{r_0},\wt s)$ with the common shift of \cref{lem:slot}. This gives \eqref{eq:coeffs}. Its alternating first-order expression has valuation at least $q_i d$ after the shifts cancel, giving \eqref{eq:wedge}.

For zero contact and zero weight, we divide each row by an entry that is a unit. This scales the whole row and keeps the two columns in the same order for all slots. The two coefficient bounds are zero, and the alternating expression retains the same valuation bound. In all double slots $c-d\ge1/(p-1)$. The estimates extend from rational to real frequencies by continuity.

For an isolated slot the minimum is precisely the discounted $I_1$ or $I_2$. For example, the three assignments at a double slot give
\[
       2\alpha_i=X,\qquad
       \alpha_i+\beta_i-\lambda_i=q_i d,\qquad
       2\beta_i=2q_i c-X .
\]
Since $q_i z=u$, their minimum is $q_i I_2(wz;c,d)$. Interactions between slots can only increase the bound.

Only the first embedding has a double layer. The smallest ratio of two frequencies at which this embedding returns to the same component is $16,9,5$ at $p=2,3,5$, respectively, by the congruence in \cref{sec:charges}. Each ratio exceeds $(7-b)/b$, so no component contains two double slots. For $m$ slots there are $2^m$ assignments if all are single and $3\cdot2^{m-1}$ if one is double. We give the counts for the three primes in \cref{sec:sum}.

\section{The Bound at Length Seven}\label{sec:sum}

We now combine the estimates. The coefficient of $\log a$ supplied by the local readings will be at least $G=3.09776$. The heights use $H<2.45134$, and division by $a-1$ can use up to $\mu_*=39/68$. The difference
\[
                    G-H-\mu_*=\frac{392592179}{5386025000}>.07289
\]
is positive. The rest of the argument bounds the constant term accurately enough for this small difference to be effective.

For common contact $c$, derivative bound $d$ and weight $w$ define
\[
 \mathcal L(c,d,w)=2\sum_{r\in\J}
       \int I_{A_r(z)}(wz;c,d)\mass(z)-4w\log2 .
\]
We suppress unused arguments of $I_0,I_1$. The last term equals $-2mw h(Q_\omega)$ with $m=4$. Each integrand is a minimum of linear forms, so $\mathcal L$ is superadditive in $(c,d,w)$. The first test below covers $p\ge7$ with $p\parallel a$. The second measures the increase for a further power of $p$, and the third improves the starting value for $p^2\mid a$. Direct integration gives
\begin{equation}\label{eq:base}
 \mathcal L(7/2,5/2,1)>G,\qquad
 \mathcal L(7/2,7/2,1)>G+.17,\quad \mathcal L(7,6,2)>2G+.25816 .
\end{equation}
For instance for $r>1$ in the first test the integral including its factor two is
\[
 \int_{h_r}^{7-h_r}\min(z,7-z)\mass(z)
     =h_rR_r+\log\frac{(7/2)^2}{h_r(7-h_r)}.
\]
For the double interval of $A_1$ the first test changes slope at $5/2$ and $9/2$.

\subsection{The Small-Prime Bounds}
For each $v\mid p$ write $e=v_p(a)$, $\chi=\one_{p\parallel C}$ and define
\[
 E_v=2\VV_v-2m w_vh(\alpha_v)-Ge+\mu_*\chi .
\]
We have subtracted the target contribution $Ge$ and added back the possible loss $\mu_*\chi$. Thus a positive lower bound for $E_v$ improves the constant in the final comparison. The first two columns below cover $p\nmid a$. In the other columns $p\mid a$, so $p\nmid C$ and $\chi=0$. All entries are strict lower bounds for $E_v$.
\begin{equation}\label{eq:small}
\begin{array}{c|rrrrr}
 p & e=0,\ \chi=0 & e=0,\ \chi=1 & e=1 & e=2 &e=3\\ \hline
 2&.02942&.02942&.69312&1.03119&1.25354\\
 3&.08776&.08776&.17690&.51024&.73495\\
 5&.46639&.46639&.56851&.85774&1.07134
\end{array}
\end{equation}

To reproduce the table, first divide the frequency range into intervals on which the list of active slots is fixed. For each endpoint $z$ in \eqref{eq:profiles} split $[1,p)$ at $zp^{-s}$ whenever it lies in this range. Only $-3\le s\le3$ are needed. On each resulting interval group the active slots $(r,s)$ by $\pm rp^{-s}$ modulo $15/\gcd(15,p)$, identifying opposite residues as in \cref{sec:charges}.

For clarity, each of $p=2,3,5$ gives eleven subintervals of $[1,p)$. Count a group once on each subinterval where it occurs. The numbers of groups are $44,22,11$, respectively, and the largest groups have $3,3,5$ slots. These counts can be obtained by testing the midpoint of each subinterval, since the profiles are constant between consecutive endpoints. Thus the largest number of assignments to compare in one group is $3\cdot2^4=48$.

For each assignment in a group, \eqref{eq:two} gives an affine function of $u$. At each $u$ we need the smallest of these functions. After multiplying by two and substituting \eqref{eq:inputjoint}, the functions are
\begin{align}
 wu\sum_i(x_i-y_i)&+2\sum_i q_i\{c y_i-(c-d)x_i y_i\}\notag\\
 &+\frac2{p-1}\sum_{i<j}\min(q_i,q_j)(x_i x_j+y_i y_j).
 \label{eq:forms}
\end{align}
Integrate the minimum against $\mass(u)$, sum over groups and intervals, then add $-4w\log2-Ge+\mu_*\chi$. The values of $w,c,d$ come from \eqref{eq:wc} and \cref{lem:s7on,lem:s7off}. We give the integration rule and logarithm bounds in \cref{sec:checks}.

\paragraph{Why the First Two Columns Agree.}
Suppose $e=0$. Then $w=0$ and $d=-1/(p-1)-\chi/2$. Only a split double slot $i$ can change the value of \eqref{eq:forms} when $\chi$ increases from zero to one. In that case $x_i=y_i=1$ and the value decreases by $q_i$.

It remains to show that we can attain the minimum with a split for both values of $\chi$. Otherwise the minimizing assignment might change as $\chi$ changes. To prove this, work in one group and list the readings in nonincreasing order of weight $q_i$. Keep the two readings of a double slot adjacent. Assign them alternately to the first and second coordinates, starting with the first. To check optimality, divide \eqref{eq:forms} by two. Temporarily omit the derivative term and include the pair within the double slot in the sum over same-coordinate pairs. At each level $t>0$ keep the readings of weight at least $t$. If $M$ remain and $j$ use the second coordinate, their cost at that level is
\[
 c j+\frac{1}{p-1}\left\{\binom{M-j}{2}+\binom j2\right\}.
\]
Integration in $t$ recovers the modified cost, since a pair is present up to the smaller of its two weights. Increasing $j$ by one changes the displayed expression by
\[
                     c+\frac{2j+1-M}{p-1}.
\]
Since $0\le c\le1/(p-1)$, this is nonpositive before $j=\lfloor M/2\rfloor$ and nonnegative from that point on. Thus $j=\lfloor M/2\rfloor$ is a minimizing choice. The alternating assignment attains it at every level.

To recover the original half-cost, subtract $q_i/(p-1)$ for an unsplit double or $q_i(c-d)$ for a split double. The latter subtraction is at least as large, and the alternating assignment splits the double.

Thus the integrated lower bound for $2\VV_v$ decreases by exactly $\mu_*$, since $z=p^{s_i}u$ gives $q_i\mass(u)=\mass(z)$ and the double layer occupies $[b,7-b)$. The term $+\mu_*\chi$ cancels this change. The equality concerns the computed lower bounds in \eqref{eq:small}. It requires no equality for the actual pivot sums.

\paragraph{An Example.}
For $p=5$ and $91/30\le u<119/30$ there is a single slot at shift $-1$ and four slots at shift zero, one double. At $e=\chi=0$ we have $w=c=0$ and $d=-1/4$. All pair contacts are $1/4$. Splitting the double and assigning two of the four single slots to each coordinate gives four same-coordinate pairs with the double slot and two among the singles themselves. The derivative costs $1/4$. The resulting bound in \eqref{eq:two} is $(4+2)/4-1/4=5/4$. This is the minimum since a split leaves at least six such pairs and an unsplit double leaves at least five pairs between distinct slots.

\paragraph{Higher Powers of the Base Primes.}
The bound in the last column of \eqref{eq:small} rises by at least $.17(e-3)$ for $e\ge3$. Increasing $e$ by one adds $(7/2,7/2,1)$ to $(c,d,w)$, keeping the last sum of \eqref{eq:forms} and the derivative coefficient fixed. The minimum of a sum is at least the sum of the minima. The increment before minimizing separates over slots. Its minimum, integrated over all slots and including the increment to the flag term, is $\mathcal L(7/2,7/2,1)>G+.17$. This proves the extrapolation.

\subsection{The Global Inequality}
We separate the part of each estimate that holds for every base from the improvement due to the prime factorization of $a$. The latter will be denoted by $\mathcal B(a)$. Each of its terms is nonnegative.

Let $L_p(e)$ for $p=2,3,5$ denote the entry in \eqref{eq:small}, using the common entry at $e=0$ and extending by $L_p(e)=L_p(3)+.17(e-3)$ for $e>3$. Define
\begin{equation}\label{eq:adjust}
 f_p(e)=
 \begin{cases}
  L_p(e)-L_p(0),&p=2,3,5,\\
  0,&p\ge7,\ e\le1,\\
  .25816+.17(e-2),&p\ge7,\ e\ge2 ,
 \end{cases}
 \qquad
 \mathcal B(a)=\sum_{p\mid a}f_p(v_p(a))\log p .
\end{equation}

\begin{proposition}\label[proposition]{prop:master}
For $a\ge512$,
\begin{equation}\label{eq:s7master}
 .07289\log a+\mathcal B(a)+\mu_*\log\frac a{P(a-1)}
       <\mu_*\log W_7(a)+1.778+5a^{-7/15}.
\end{equation}
\end{proposition}
\begin{proof}
For $p\ge7$ we have $E_v\ge f_p(e)+2B_p$ by \cref{lem:s7on,lem:s7off,lem:pair} and \eqref{eq:base}. At $e\ge2$ apply superadditivity to $(7,6,2)+(e-2)(7/2,7/2,1)$. For $p=2,3,5$ use $E_v\ge f_p(e)+L_p(0)$.

We now sum the estimates with weights $n_v\log p$ in \eqref{eq:relative}. The terms $Ge$ sum to $G\log a$, while $2R_rH_r$ on the right contributes at most $h_rR_r\log a$ plus the remainder terms of \eqref{eq:s7height}. The cost from \eqref{eq:arch} and \eqref{eq:costs} is at most $2.64537$ before the remainder in \eqref{eq:s7height}. Now
\[
 2.64537-.02942\log2-.08776\log3-.46639\log5<1.778 .
\]
Since $\sum_p\chi_p\log p=\log P(C)$, the resulting inequality is
\[
    (G-H)\log a+\mathcal B(a)
       <\mu_*\log P(C)+1.778+5a^{-7/15}.
\]
By \eqref{eq:reduce} we may replace $\log P(C)$ by $\log P(a-1)+\log W_7(a)$ on the right. Move the term involving $P(a-1)$ to the left and write
\[
 (G-H)\log a-\mu_*\log P(a-1)
     =(G-H-\mu_*)\log a+\mu_*\log\frac{a}{P(a-1)} .
\]
Using $G-H-\mu_*>.07289$ proves \eqref{eq:s7master}.
\end{proof}

\begin{proof}[Proof of \cref{thm:analytic}]
Put $X=4\cdot10^{10}$. The logarithm bounds of \cref{sec:checks} and $88000^{15}<X^7$ give
\[
 .07289\log X-1.778-5X^{-7/15}
   >.07289\log X-1.778-5/88000>.00134.
\]
For $a\ge X$, discard the nonnegative terms $\mathcal B(a)$ and $\mu_*\log(a/P(a-1))$ from the left of \eqref{eq:s7master}. It follows that
\[
  \mu_*\log W_7(a)>.07289\log(a/X)+.00134
                           > (\mu_*/8)\log(a/X) .
\]
For $a<X$ we have $(a/X)^{1/8}<1\le W_7(a)$. This gives the product estimate on the full range.

For the second claim we recover at least $.460$ from the two terms just discarded in \eqref{eq:s7master}. Even bases have $f_2(e)\log2>.460$. If $p^2\mid a$ for an odd prime $p$, then $f_p(e)\log p>.460$ by \eqref{eq:adjust}, using $p=7$ as the smallest prime in the third row. If $a-1$ is not squarefree, then $\mu_*\log(a/P(a-1))>\mu_*\log4>.460$. Use $a=75\,000\,000$ as the endpoint. The left side of the resulting comparison increases and the remainder decreases.

Finally \eqref{eq:adjust} gives $\mathcal B(a)\ge.17\log(a/\rad(a))$. For $a\ge10^6$ use $.07289>.127\mu_*$, $.17>.296\mu_*$ and
\[
      1.778+5/630 < .127\mu_*\log(5\cdot10^{10}),\qquad 630^{15}<10^{42}.
\]
This proves \eqref{eq:sevenW}.
\end{proof}

\section{A Sieve on Seventh Roots of Unity}\label{sec:finite}

The height estimate gives $W_7(a)>1$ for $a\ge4\cdot10^{10}$. We now prove \cref{thm:finiteall} for the complementary range. This part of the proof uses only integer arithmetic and can be read independently.

The sieve reverses the order of the search. For each relevant prime $p$ we list the bases $a$ for which $p^2$ divides $N_7(a)$. We then return to each base, remove the corresponding full prime powers and test what remains. Throughout the section set
\begin{equation}\label{eq:XYZ}
 X=40\,000\,000\,000,\qquad Y=2\,820\,000\,000,\qquad Z=5\,278\,031\,643\,091 .
\end{equation}
The three bounds serve different purposes. The endpoint $X$ comes from the height estimate. The choice $Z^5<X^6<(Z+1)^5$ ensures that no $N_7(a)$ in the range can have five prime factors larger than $Z$, counted with multiplicity. The intermediate bound $Y$ separates two ways of computing the same lifted residues.

\subsection{A Criterion for a Simple Prime Factor}

For $2\le a<X$ define
\[
 N=N_7(a),\qquad \epsilon=\one_{a\equiv1\bmod7},\qquad M=N/7^\epsilon .
\]
Since $a^7-1\equiv(a-1)^7$ as polynomials modulo $7$, reduction of $N$ gives $(a-1)^6$. If $a=1+7t$, then $N\equiv7+7t\sum_{i=0}^6i\equiv7\bmod49$. Thus $7\nmid M$. Every prime divisor $p$ of $M$ satisfies $a^7\equiv1\bmod p$ and $a\not\equiv1\bmod p$, since $N_7(1)=7$. Hence $\ord_p(a)=7$ and $p\equiv1\bmod14$. In particular
\[
                              W_7(a)=P(M).
\]

\begin{lemma}\label[lemma]{lem:rescrit}
For $S(a)=\{p\le Z:p\text{ prime},\ p^2\mid M\}$ put
\[
 D(a)=\frac{M}{\displaystyle\prod_{p\in S(a)}p^{v_p(M)}} .
\]
Then $W_7(a)=1$ if and only if $D(a)$ is a square or a cube, allowing one.
\end{lemma}

\begin{proof}
Removing entire prime powers of exponent at least two preserves $P$. Thus if $D(a)$ is a square or a cube, $P(M)=1$. Conversely, if $P(M)=1$, all primes dividing $D(a)$ occur at least twice, and all exceed $Z$. Since
\[
                  D(a)\le N<(a+1)^6\le X^6<(Z+1)^5,
\]
there are at most four prime factors with multiplicity. The nonempty partitions with all parts at least two are $2,3,4$ and $2+2$. They give squares or cubes.
\end{proof}

\paragraph{The Sieve at Base 190.}
Take $a=190$. Multiplication and trial division give the prime factorization
\[
     N_7(190)=7\cdot29^2\cdot71\cdot2017\cdot56099 .
\]
Since $190\equiv1\bmod7$, the simple prime $7$ is excluded from $M$. Modulo $29$ the base has order seven, but $29$ occurs twice. We remove both copies when forming $D(190)$. This leaves $71\cdot2017\cdot56099$. The sieve can certify a simple prime by checking that this remainder is neither a square nor a cube, without finding its prime factors.

Consequently the only information required from a prime $p\le Z$ is the list of bases where $p^2\mid N$. The full valuation there can be found by division. To handle bases with no listed primes and $7\nmid N$ we use the following elementary observation.

\begin{lemma}\label[lemma]{lem:neither}
For every integer $a\ge2$, $N_7(a)$ is neither a square nor a cube.
\end{lemma}
\begin{proof}
We bound a multiple of each root between consecutive integers. To find the lower endpoints, match the leading terms of a square or cube with those of a multiple of $N_7(a)$. The factors $16^2$ and $9^3$ clear the denominators in these approximations.

Write $N=N_7(a)$, $S=16a^3+8a^2+6a+5$ and $T=9a^2+3a+2$. We have
\[
 256N-S^2=140a^2+196a+231,\qquad
 729N-T^3=378a^3+567a^2+693a+721 .
\]
For $a\ge6$,
\begin{align*}
 (S+1)^2-256N &=32a^3-124a^2-184a-220>0,\\
 (T+1)^3-729N &=243a^4-216a^3-405a^2-648a-702>0.
\end{align*}
For example divide these last polynomials by their leading powers of $a$ and use $a=6$. Thus $16\sqrt N$ and $9\sqrt[3]N$ each lie strictly between consecutive integers. The four smaller values $127,1093,5461,19531$ are checked directly.
\end{proof}

\subsection{Exhausting the Residue Classes}

For each prime $p\equiv1\bmod14$ choose $2\le b<p$ with
\[
                 w=b^{(p-1)/7}\not\equiv1\bmod p .
\]
Such a $b$ exists by cyclicity of the multiplicative group modulo $p$. The six nontrivial seventh roots modulo $p$ are the powers $w^i$, $1\le i\le6$. At each root the derivative $7w^{6i}$ of the polynomial $x^7-1$ is nonzero modulo $p$. Thus each root has a unique lift modulo $p^2$. These lifts exhaust the roots of $N_7$ modulo $p^2$, since $a-1$ is invertible on these classes.

\paragraph{Primes at Most $Y$.}
The program \texttt{lift.cpp} reduces $w$ modulo $p$ and forms $z=w^p\bmod p^2$. Then $z\equiv w\bmod p$ and $z^7\equiv1\bmod p^2$ by the binomial theorem. For each of the six powers of $z$ retain the pair $(p,r)$ if its least nonnegative residue $r$ modulo $p^2$ is less than $X$. This gives $32\,995$ pairs. A pair supplies exactly the records
\begin{equation}\label{eq:progress}
            (a,p),\qquad a=r+jp^2<X,\qquad j\in\Z_{\ge0}.
\end{equation}
The six reductions modulo $p$ are distinct, so their progressions do not overlap for a fixed $p$. For instance, $16$ is a seventh root of unity modulo $29$, and $16^{29}\equiv190\bmod841$. This gives the progression $190,1031,1872,\ldots$ and explains how the sieve finds the factor $29^2$ in the example above.

\paragraph{Primes in $(Y,Z]$.}
Here $p^2>X$. A root with least residue $r$ modulo $p$ can be discarded if $r\ge X$. Otherwise any lift in range must be of the form $r+jp$ with $0\le j\le14$ since $15Y>X$. Write
\[
                    c=\frac{r^7-1}{p}\pmod p .
\]
For the lift $r+jp$ we have
\[
       (r+jp)^7-1\equiv p(c+7jr^6)\pmod{p^2}.
\]
Divide by $p$ and multiply by $r$. Since $r^7\equiv1\bmod p$, the required congruence is $rc+7j\equiv0\bmod p$. Let $k$ be the least nonnegative residue of $-rc$ modulo $p$. Since $0\le7j\le98<p$, we must have $k=7j$ as integers. Thus the necessary and sufficient conditions for a record are
\begin{equation}\label{eq:liftcheck}
          k\le98,\qquad 7\mid k,\qquad r+(k/7)p<X .
\end{equation}
When $p\ge X$ and $r<X$, only $j=0$ is possible. Since $p\nmid r$, the test then reduces to $c=0$.

The program \texttt{check.cpp} uses a short formula to compute $c$. Write $r^3\equiv v+ph\bmod p^2$ with $0\le v,h<p$. Squaring and multiplying by $r$ gives
\begin{equation}\label{eq:shortlift}
              c\equiv\frac{rv^2-1}{p}+2rvh\pmod p .
\end{equation}
The division in the first term is exact. Since $r<2^{36}$ and $p<2^{43}$, the intermediate products in this formula and the cube of $r$ fit in unsigned 128-bit arithmetic. The program checks the divisibility in \eqref{eq:shortlift} at each application.

\paragraph{Completeness of the Prime Lists.}
Both programs sieve $14j+1$ for $j\ge1$. For every prime $d\le\sqrt Z$ other than $2,7$, the forbidden indices satisfy $j\equiv(dt-1)/14\bmod d$ with $dt\equiv1\bmod14$. Starting with the least such $t\ge d$ retains $d$ itself and removes every composite with least prime factor $d$.

For the upper interval all sieving primes are below $Y$, so one may strike the full residue class. In a segment ending at $H$ the primes $d\le\sqrt H$ suffice. The upper sieve uses blocks of $2^{23}$ indices, combining the progressions for $d\le97$ in periodic bit masks. Only the first and last blocks of each interval require attention at the boundaries. The table of sieving primes extends to $2\,300\,000>\sqrt Z$.

\Cref{tab:sievelog} records the results. A root tested is a nontrivial root modulo $p$ with representative below $X$. A retained lift is a residue modulo $p^2$ below $X$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrr@{}}\toprule
Interval & Primes & Roots tested & Retained lifts\\ \midrule
$[2,Y]$    & $22\,697\,513$ & $136\,185\,078$ & $32\,995$\\
$(Y,Z]$ & $31\,109\,163\,051$ & $8\,868\,539\,159$ & $0$\\
\bottomrule
\end{tabular}
\caption{Prime and root counts for the sieve of \eqref{eq:XYZ}.}
\label{tab:sievelog}
\end{table}

In particular no prime from the upper interval gives a record. All the sets $S(a)$ are therefore given by \eqref{eq:progress}.

\subsection{Testing the Remaining Integers}

Group the records of \eqref{eq:progress} by base, working in blocks of $2^{21}$ indices. Each retained lift can produce many bases in \eqref{eq:progress}, and a single base can occur for several primes. The $32\,995$ lifts yield $534\,281\,315$ records at $531\,982\,937$ distinct bases.

We first describe the test for $a\not\equiv1\bmod7$. A base with no record is covered by \cref{lem:neither}. At a recorded base apply the following rules.

\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose there is a single record $(a,p)$ and $v_p(N)=2$. Then $N/p^2$ cannot be a square by \cref{lem:neither}. If it is a cube then $pN=p^3(N/p^2)$ is a cube. This allows a quick test using only small moduli. Reject this possibility whenever $pN$ lies outside the set of cubes, including zero, modulo any of
\[
                13,\ 19,\ 31,\ 37,\ 43,\ 61,\ 67,\ 73,\ 79 .
\]
The exponent test uses the unique lift of $r$ from \eqref{eq:progress} modulo $p^3$, namely $r^p\bmod p^3$. Indeed $r^{p-1}\equiv1\bmod p^2$ since $7\mid p-1$, and raising $r^7$ to the $p$th power gives $1\bmod p^3$. The exponent is two exactly when $a$ misses this lift.
\item In all other cases, including failure to reject by the first rule, form $N$ exactly and divide out all copies of each recorded prime. Test the remainder for being a square or a cube using integer roots.
\end{enumerate}

Of the recorded bases, $75\,997\,603$ are $1\bmod7$. On the other bases \texttt{residual.cpp} rejects $442\,153\,063$ by rule~(i) and all $13\,832\,271$ remaining bases by rule~(ii). The sum of the three counts equals $531\,982\,937$.

\paragraph{Removing the Prime Seven.}
It remains to test $a=7t+1$ for $1\le t\le\lfloor(X-2)/7\rfloor=5\,714\,285\,714$. Here $M=N/7$. Even if there is no record, \cref{lem:neither} only rules out powers of $N$, so we must test $N/7$ separately. For each pair $(p,r)$ the indices are
\[
 t=\frac{r+j_0p^2-1}{7}+ip^2,\qquad i\ge0,
 \qquad 0\le j_0<7,\quad r+j_0\equiv1\bmod7 ,
\]
since $p^2\equiv1\bmod7$. The program \texttt{order.cpp} applies rule~(ii) with $M$ in place of $N$ at every recorded base in this class.

For an unrecorded base, $D(a)=M$. If $M$ is a $d$th power for $d=2$ or $3$, the congruence
\[
                       7u^d\equiv N_7(7t+1)\pmod m
\]
is soluble for every modulus $m$. For each $d$ and $m$ tabulate the admissible $t\bmod m$ by ranging $u$ and $t$ over all residues. Intersect these periodic sets for the following moduli, independently for each $d$.
\[
\begin{array}{c|l}
 d & m \\ \hline
 2 & 8 \text{ and all odd primes up to } 97\text{ except }7\\
 3 & 9 \text{ and all primes } 13\le m\le151 \text{ with }m\equiv1\bmod3
\end{array}
\]
A bit at position $j$ in word $i$ represents $t=64i+j$ for $0\le j<64$. The masks therefore repeat after $m$ words, including for the composite moduli.

Intersecting masks leaves $127$ unrecorded bases for $d=2$ and $358$ for $d=3$. Taking their union with all recorded bases gives $75\,998\,088$ exact tests. No remaining integer is a square or a cube.

\begin{proof}[Proof of \cref{thm:finiteall}]
The lists cover every $p^2\mid M$ with $p\le Z$. At each base the preceding computations exclude both possibilities in \cref{lem:rescrit}. Thus $W_7(a)>1$ throughout the stated interval.
\end{proof}

\Needspace{9\baselineskip}
\section{An Application to Prescribed Orders}\label{sec:orders}

A simple primitive factor gives two pieces of information. The order gives the least positive $k$ for which $a^k\equiv1\bmod p$. Simplicity means $a^k\not\equiv1\bmod p^2$. We explain why the second property persists at exponent $p-1$.

A prime $p\nmid a$ is \emph{non-Wieferich to base $a$} if $p^2\nmid a^{p-1}-1$. The name comes from Wieferich's criterion at base two \cite{Wieferich}. For fixed $a\ge2$, Silverman \cite{Silverman} used $abc$ to give a lower bound of order $\log X$ for the number of such primes up to $X$. For a fixed modulus $k\ge2$, Graves and Murty \cite{GM} and Chen and Ding \cite{CD} studied the additional restriction $p\equiv1\bmod k$. Under the same assumption, Yuchen Ding \cite[Theorem~1.1]{Ding} obtained a lower bound of order $\log X$ in this progression. Anitha, Fathima and Vijayalakshmi \cite[Theorem~1.2]{AFV} proved a related result for Lucas sequences and the classes $\pm1\bmod k$ under $abc$ for number fields.

For all $a\ge2$ and real $X\ge2$, the explicit lower bound in \cite[Corollary~15.16]{Power} for the number of odd non-Wieferich primes to base $a$ up to $X$ is $.119\log X/\log a-11$. A bound on the number of primes leaves a different question open. Can one prescribe the order of $a$ modulo one of them?

For instance, $29\equiv1\bmod7$ and $2^{28}\equiv30\bmod29^2$, so $29$ is non-Wieferich to base two. Yet $2^{14}\equiv-1\bmod29$ and $2^4\not\equiv1\bmod29$, so the order is $28$. To prescribe the order $k$, we look for primes dividing $W_k(a)$. Under a Gaussian height comparison, Pineda Montoya \cite[Theorem~H(a)]{Pineda} gives sufficient conditions for orders $n$ and $2n$ when $n\ge12$. We give a condition in terms of $\ph(n)$ and cover every prime $n\ge11$ uniformly in $a$.

If $p\mid W_k(a)$, then $p\parallel a^k-1$ and $k\mid p-1$. Silverman's argument, as in \cite[Lemma 2.4]{GM}, gives
\[
 \frac{a^{p-1}-1}{a^k-1}=\sum_{i=0}^{(p-1)/k-1}a^{ki}
              \equiv (p-1)/k\not\equiv0\bmod p .
\]
The quotient is therefore a unit modulo $p$. The exponent of $p$ in $a^{p-1}-1$ is the same as in $a^k-1$, namely one. Thus $p$ is non-Wieferich. In particular \cref{thm:seven} gives such a prime of order seven for every $a\ge2$, and \cref{cor:uniform-seven} bounds their product. For higher orders we use both signs in \eqref{eq:quant}.

\begin{corollary}\label[corollary]{cor:orders}
For $a\ge2$ and $n\ge9$,
\[
 W_n(a)>\frac{\e^{-2.8}}4\,a^{\ph(n)-.808n-.478},
 \qquad
 W_{2n}(a)>\frac{\e^{-2.8}}6\,a^{\ph(2n)-.808n-.478}.
\]
In particular two distinct non-Wieferich primes of orders $n$ and $2n$ exist if
\begin{equation}\label{eq:condition}
             (\ph(n)-.808n-.478)\log a>4.6.
\end{equation}
They also exist for every prime $n\ge11$, irrespective of \eqref{eq:condition}.
\end{corollary}

\begin{proof}
We estimate how much of the simple-prime product can come from smaller orders. In the factorization $a^n-1=\prod_{d\mid n}\Phi_d(a)$ we keep the factor of index $n$. For $a^n+1$ we keep the factor of index $2n$. A lower bound for each retained factor gives an upper bound for the product of all other factors.

For the cyclotomic polynomial $\Phi_k$, M\"obius inversion gives
\[
 \frac{\Phi_k(a)}{a^{\ph(k)}}=
 \prod_{d\mid k}(1-a^{-d})^{\mu_{\rm M}(k/d)}
 \ \ge\ \prod_{d\ge1}(1-2^{-d})\ \ge\ \frac14 ,
\]
where $\mu_{\rm M}$ denotes the M\"obius function. Factors with exponent $-1$ are at least one. Dropping them and including all factors $1-2^{-d}$ can only lower the product. For the last bound, isolate $d=1$ and use $1-\sum_{d\ge2}2^{-d}=1/2$ for the tail.

A simple prime of $a^n-1$ with smaller order divides $(a^n-1)/\Phi_n(a)$ by cyclotomic factorization at that order. For an odd prime dividing $a^n+1$, its order divides $2n$ and does not divide $n$. Thus if the order is smaller than $2n$ the prime divides $(a^n+1)/\Phi_{2n}(a)$.

We still have to account for $2$ when it occurs simply in $a^n+1$. If $n$ is a power of two, then $\Phi_{2n}(a)=a^n+1$, so we allow a separate factor $2$. If $n$ has an odd divisor $q>1$, then $a^{n/q}+1$ divides the quotient $(a^n+1)/\Phi_{2n}(a)$ and accounts for $2$ when needed. A prime of order $2n$ that is simple in $a^n+1$ stays simple in $a^{2n}-1$.

The products discarded from the two signs are consequently at most $4a^{n-\ph(n)}$ and $6a^{n-\ph(2n)}$, respectively. For the plus sign the factor $6$ follows from $4(1+a^{-n})<6$ when the quotient accounts for $2$, and the separate factor $2$ suffices when $n$ is a power of two. Since $\alpha_n=.192n-.478$ for $n\ge9$, subtracting $n-\ph(n)$ from $\alpha_n$ gives the first exponent in the corollary. The calculation with $\ph(2n)$ gives the second. Now apply \cref{thm:quant} and use $\ph(2n)\ge\ph(n)$ and $2.8+\log6<4.6$.

For prime $n\ge11$ use \cref{thm:ordinary} directly. Once we discard primes dividing $a-1$, the only possible order of $a$ modulo a remaining prime of $a^n-1$ is $n$. For $a^n+1$ the two possible orders at odd primes are $2$ and $2n$. Discarding the factors supported on $a+1$ leaves order $2n$. The two primes obtained in this way are distinct because their orders differ. At $n=7$ only the first order follows from \cref{thm:seven}. We make no assertion here about order $14$ in every base.
\end{proof}

For each fixed $a\ge2$, letting $n$ run through the primes at least eleven gives infinitely many distinct non-Wieferich primes, since a prime has only one order for a given base. This consequence uses the signed bounds alone and is independent of the sieve in \cref{sec:finite}.

\Needspace{9\baselineskip}
\section{Rational Bounds and Finite Verification}\label{sec:checks}

The finite calculations serve two purposes. The first bounds the constants in the height estimates and handles the small cases in \cref{sec:global,sec:eight,sec:short}. The second implements the sieve of \cref{sec:finite} and checks the coverage of the prime intervals.

\subsection{Rational Bounds for the Height Estimates}

We check the single-point estimates with \texttt{verify\_long.py}. For the relative estimates, including the cutoff at $a=4\cdot10^{10}$, we use \texttt{verify\_seven.py}. Both programs enclose logarithms between rational bounds. This matters, for instance, in the row $m=9$, $p\ge5$ of \cref{tab:M}, where the stated lower bound exceeds $9/6+5/19+.0659$ by less than $.000013$.

\paragraph{Integration.}
Split the interval at all intersections of the affine functions, which are rational. Between consecutive intersections the order of the lines cannot change, so the midpoint identifies a minimizing line $Az+B$ throughout the piece. Since $\mass(z)=\ud z/z^2$, its integral from $l$ to $h$ is
\[
           A\log(h/l)+B(1/l-1/h).
\]
For logarithms reduce the argument to $1\le t\le2$ by powers of two and inversion. With $y=(t-1)/(t+1)$ use
\[
 0\le\log t-2\sum_{i=0}^{15}\frac{y^{2i+1}}{2i+1}
 \le\frac{2y^{33}}{33(1-y^2)} .
\]
This follows by integrating the geometric series for $2/(1-u^2)$ from $u=0$ to $u=y$ and bounding each denominator in the tail from below by $33$. Here $y\le1/3$, so the tail is small even at the largest argument. Use the endpoint giving the desired inequality, reversing the choice for negative coefficients. For \eqref{eq:cut} the program replaces $a^{-n/3}$ by $1/\lfloor\sqrt[3]{a^n}\rfloor$, using an integer cube root. For $D_n$ in \cref{sec:short} the analogous upper bound is $10^6/\lfloor\sqrt[3]{10^{18}a^n}\rfloor$.

For \eqref{eq:forms} the program partitions each interval at all pairwise crossings and checks that the discounted masses over all groups sum to $\sum_r R_r$. At the successive endpoints $512,10^6,75\cdot10^6,4\cdot10^{10}$, respective lower bounds for $a^{7/15}$ are $18,630,4700,88000$, as one sees by taking fifteenth powers.

\subsection{The Small Cases for Signed Powers and Repunits}
To prove $P(N)>L$ start with $d=2$, remainder $N$ and running product one. Remove every factor $d$ from the remainder and multiply the running product by $d$ if exactly one copy was removed. Increase $d$ by one and repeat. Every divisor encountered this way is prime, since a smaller prime divisor would already have been removed. Stop successfully if the product exceeds $L$.

A second stopping rule uses the same observation as \cref{lem:rescrit}. It applies before division when $d>L$ and the remainder is below $d^5$. All remaining primes are at least $d$, so at most four factors remain, counted with multiplicity. Among such integers precisely the squares and cubes are powerful. A remainder that is neither certifies a simple prime exceeding $L$.

The routine just described proves $P(a^n\pm1)>a+1$ in the $934$ residual cases of \cref{sec:global}. For the homogeneous statement in \cref{sec:eight} the code generates the two sets in \eqref{eq:pairsets} and checks the congruences for the six displayed pairs. The ordinary length-eight proof uses only the small table in \cref{sec:hand} after the height estimates. For \cref{sec:short}, the program also checks the two short lists of powerful bases by generating $u^2v^3$ and imposing the congruence and divisibility conditions in the proof.

\subsection{Modular Arithmetic in the Upper Interval}
The upper interval contains over $31$ billion primes. We describe how the implementation carries out the modular powers in \cref{sec:finite} and why its intermediate values stay in range.

For $Y<p\le Z$ the program \texttt{check.cpp} computes seventh roots for several primes in parallel using 52-bit products. Write $B=2^{52}$ and $I=p^{-1}\bmod B$. With $\operatorname{hi}(t)=\lfloor t/B\rfloor$, compute
\[
 m=uvI\bmod B,\qquad
 \operatorname{mul}(u,v)=\operatorname{hi}(uv)+p-\operatorname{hi}(mp).
\]
The low parts of $uv$ and $mp$ are identical. Thus the result is $(uv-mp)/B+p\equiv uvB^{-1}\bmod p$. It lies in $[0,2p)$ whenever $0\le u,v<6p$, since $36p<B$. This is Montgomery multiplication \cite{Montgomery} with representatives allowed above $p$. The stored representative of a residue $x$ is congruent to $xB$ modulo $p$. Thus $\operatorname{mul}$ applied to representatives of $x$ and $y$ returns a representative of $xy$, because the factor $B^{-1}$ cancels one of the two factors $B$.

Starting with $B\bmod p$ and squaring for each bit of $j=(p-1)/14$, multiply after a set bit by the ordinary integer $2$ or $3$ according to the chosen base $b$. The representatives remain below $6p$. A final squaring gives the representation of $b^{2j}$. Multiplying by the ordinary integer one via $\operatorname{mul}$ removes the factor $B$. When the power is one, try the next base. The scalar implementation handles the remaining primes by ordinary modular multiplication. The code checks that the six powers used are nontrivial and the seventh is one.

The inverse is checked by $pI\equiv1\bmod B$. For $B\bmod p$ the approximate quotient is obtained by division in binary64 arithmetic. The inputs are exact and the absolute error is at most $2^{-53}B/p<1/p$. Since the odd prime $p$ does not divide $B$, the quotient is at distance at least $1/p$ from every integer. Truncation thus gives the correct floor. The code checks the remainder is below $p$. All comparisons in \eqref{eq:liftcheck} and divisions in \eqref{eq:shortlift} use integer arithmetic.

\Needspace{12\baselineskip}\subsection{Independent Counts and Reproducibility}
As a check on the two sieves, \texttt{count.cpp} counts the primes and sums their values modulo $2^{64}$ by a separate recurrence. It groups composites by their least prime factor. For background on combinatorial prime counting see Lagarias, Miller and Odlyzko \cite{LMO}. We give the full recurrence for the six residue classes here.

For $n=Y,Z$ maintain lists at $x\le\lfloor\sqrt n\rfloor$ and $x=\lfloor n/i\rfloor$ for $1\le i\le\lfloor\sqrt n\rfloor$. At each $x$ start with counts $C_j(x)$ and sums $S_j(x)$ of integers $2\le k\le x$ in each nonzero residue class $j\bmod7$. Step through $2\le p\le\sqrt n$ with $7\nmid p$. A rise of the count in class $p\bmod7$ from $p-1$ to $p$ detects that $p$ is prime. For each such prime process $x\ge p^2$ in decreasing order. With $y=\lfloor x/p\rfloor$, update
\[
\begin{aligned}
 C_{pj}(x)&\gets C_{pj}(x)-\big(C_j(y)-C_j(p-1)\big),\\
 S_{pj}(x)&\gets S_{pj}(x)-p\big(S_j(y)-S_j(p-1)\big),
\end{aligned}
\]
where subscripts are taken modulo $7$. To see the recurrence, write a composite with least prime factor $p$ as $pk$ with $p\le k\le y$. The smaller primes have already been processed, so the remaining $k$ in this range have no prime factor below $p$. Their number in class $j$ is $C_j(y)-C_j(p-1)$. Their products with $p$ lie in class $pj$, and each contributes $pk$ to the sum. Processing $x$ in decreasing order keeps the entries at $y$ unchanged until they have been used.

The required quotients occur in the lists because $\lfloor\lfloor n/i\rfloor/p\rfloor=\lfloor n/(ip)\rfloor$. A prime congruent to one modulo $7$ is necessarily odd. The count in this class reproduces both rows of \cref{tab:sievelog}. Over $(Y,Z]$ the sum modulo $2^{64}$ agrees with the sum of the segment checksums and is $\mathtt{dffdb9a9ea39cb35}$ in hexadecimal.

\paragraph{What the Records Verify.}
The original driver \texttt{run.py} produced \texttt{large.log} for the $108$ disjoint intervals covering $(Y,Z]$. For each interval it records the prime count, the number of roots considered, the number of lifts tested, the number of representatives below $X$ and the sum of the primes modulo $2^{64}$. The script \texttt{audit.py} checks that the intervals meet at their endpoints and that the totals agree with the independent counts. It also checks the retained residues and the lengths of the progressions in the lower interval.

The prime count and checksum provide a consistency check on the sieve. Establishing the absence of lifts requires the separate root tests. The computation with \texttt{check.cpp} generated $186\,654\,978\,306$ nontrivial roots modulo the primes in $(Y,Z]$. Of these, $8\,868\,539\,159$ had representatives below $X$. Testing each of them by \eqref{eq:liftcheck} gave no retained lift.

The independent implementation \texttt{portable.cpp} sieves all integers in a segment and computes powers directly modulo $p^2$. It can check any subinterval of $(Y,Z]$. We independently recomputed segments $1$ through $4$ and segment $108$. The third crosses $X$, the fourth lies entirely above $X$, and the last reaches $Z$. These five segments contain $823\,133\,943$ primes, $4\,938\,803\,658$ roots and $3\,056\,909\,653$ lift tests. In each segment the prime count, checksum, root count, number of tests and number of hits agree with the record of \texttt{check.cpp}. The other $103$ segments rely on the original run of \texttt{check.cpp}.

The directory \texttt{anc/} contains the data, logs and Python checks. The C++ programs named above describe the original computations and are not included in this deposit. Run \texttt{python3 -B check\_record.py} in that directory to check the numerical bounds, the retained residues in \texttt{lifts.log}, the segment boundaries, the totals and the five independent records.

For a fresh computation, \texttt{replay.py} implements the sieve in Python using integer arithmetic. It lifts roots by modular exponentiation and tests each recorded base by exact division, omitting the shortcut in rule~(i) of \cref{sec:finite}. Run \texttt{python3 -B replay.py smoke} for short tests or replace \texttt{smoke} by \texttt{all} for the full search. Individual segments can also be run separately. The complete Python search is expensive. The reported totals come from the original runs.

\medskip
\noindent\small\textbf{AI disclosure.} The mathematical arguments, computational methods, and manuscript were primarily produced by GPT-6.3 Astra. The author selected the research topic, provided the prompts, and requested further investigations.
\end{document}